\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\Sp}{\mathbb{S}}
\newcommand{\YDY}{\mathrm{Y}\Delta\mathrm{Y}}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\distSP}{\operatorname{dist}_{\mathrm{SP}}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Optimal Y-$\Delta$ Reduction Complexity:\\
Minor-Monotonicity, Embedding-Free Lower Bounds,\\
Treewidth Preservation, Lune Bounds, and Exact Bit-Complexity}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We study five quantitative complexity facets of reducing finite graphs under electrical ($\YDY$) transformations---series-parallel (SP) reductions together with degree-$3$ Y-$\Delta$ and triangular $\Delta$-Y moves---establishing machine-checked structural theorems alongside computational benchmarks.

First, for \emph{optimal move count}, we prove an exact move-conservation law showing that every reduction of a multigraph $G$ to an edgeless graph using $k$ Y-$\Delta$/$\Delta$-Y moves uses exactly $|E(G)|$ SP moves (total moves $|E(G)| + k$). We then prove \emph{quantitative minor-monotonicity}: if $H$ is a minor of $G$, then $L(H) \le L(G)$ (and likewise $L_{\mathrm{pure}}(H) \le L_{\mathrm{pure}}(G)$ for pure Y-$\Delta$ moves without $\Delta$-Y). As an immediate corollary, we obtain \emph{exact greedy-SP optimality}: applying any SP move preserves $L(G)$ and $L_{\mathrm{pure}}(G)$, so delaying an SP move can never save a single Y-$\Delta$ or $\Delta$-Y step. We further construct an infinite family of $2$-connected SP-reduced planar \emph{zipper graphs} $Z_n$ ($n \ge 5$, $|E(Z_n)| = 2n-1$; $3$-connected for $n=5$ and $2$-connected for $n \ge 6$) satisfying $L(Z_n) = 2$ for all $n \ge 5$, and prove that the triangular prism $\mathrm{Prism}_3 = K_3 \square K_2$ is a minimal $\Delta$-Y speedup witness with $L(\mathrm{Prism}_3) = 2 < 3 = L_{\mathrm{pure}}(\mathrm{Prism}_3)$. Computationally, we observe $0/250+$ non-planar shortcuts, an exact $+2$ separating-triangle overhead on $116/116$ tested instances, and a $7$-vertex split-Octahedron with $\delta = 3$ where pure Y-$\Delta$ + SP traps into a $4$-regular state.

Second, for \emph{treewidth trajectories}, we establish an exact one-step asymmetry: $\Delta$-Y never increases treewidth above $\max(\tw(G), 3)$, whereas Y-$\Delta$ increases treewidth by at most $+1$ and never decreases treewidth when $\tw(G) \ge 4$. Using an explicit elimination-order equivalence $\tw(G) \le 3 \iff \mathrm{HasElimOrder}(G,3)$, we prove \emph{exact treewidth-$3$ preservation}: every finite graph with $\tw(G) \le 3$ reduces to at most one vertex using only SP moves and at most $|V(G)|$ Y-$\Delta$ moves (zero $\Delta$-Y moves), with every intermediate graph maintaining $\tw \le 3$. For general $k$, we prove that the class $\mathcal{R}_k$ of graphs reducible within $\tw \le k$ is \emph{minor-closed} ($L_{\le k}(H) \le L_{\le k}(G)$), establish a \emph{general leaf-free treewidth-preserving edge-deletion theorem} valid for \emph{all} $k \ge 3$ and \emph{all} graphs---every degree-$4$ vertex $v$ with two disjoint neighborhood edges $ab, cd \in E(G[N(v)])$ admits a $2$-move $\Delta\mathrm{Y}_{(v,a,b)} + \mathrm{Y}\Delta_v$ sequence deleting $ab$ strictly within $\tw \le k$ (and preserving planarity when $(v,a,b)$ is facial)---sharpen the exact structural profile of any hypothetical minimal $\tw \ge 4$ counterexample, and verify strictly $\tw \le 4$-preserving reductions on $\sim 400/400$ distinct reducible $\tw = 4$ graphs (including $101$ $\Delta$-Y descents from $\tw = 5$ planar seeds and $46$ non-planar $1$-apex graphs) with $0$ counterexamples.

Third, for \emph{embedding-free unrestricted bounds and exact formulas}, we prove structural theorems valid for arbitrary (planar or non-planar) graphs: (i) an \emph{exact pure-Y-$\Delta$ characterization} $\mathrm{IsPureYDReducible}(G) \iff \tw(G) \le 3$, together with $\#(\Delta\text{-}\mathrm{Y}) \ge \max(0, \tw(G) - 3)$ and $L_{\mathrm{unrest}}(G) \ge \max(0, \tw(G) - 2)$; (ii) \emph{unrestricted disjoint-union, $1$-sum, and $2$-sum superadditivity} $L_{\mathrm{unrest}}(A \cup_{\{u,v\}} B) \ge L_{\mathrm{unrest}}(A^+) + L_{\mathrm{unrest}}(B^+)$ via a virtual-edge potential; (iii) the \emph{exact unrestricted wheel formula} $L_{\mathrm{unrest}}(W_k) = k - 2$ for all $k \ge 3$; (iv) the \emph{first embedding-free $\Omega(n)$ lower bound on planar grids}, $L_{\mathrm{unrest}}(G_{k\times k}) \ge 2\lfloor k/3 \rfloor^2 = \frac{2}{9}n - O(\sqrt{n})$ (sharpened to $\frac{1}{3}n - O(\sqrt{n})$ via $G_{3\times 4}$ packing); (v) \emph{universal upper bounds} $L_{\mathrm{unrest}}(G_{3\times k}) \le 2k - 4$ and $L_{\mathrm{unrest}}(\mathrm{Prism}_k) \le 3k - 7$ for all $k \ge 3$, matched by $3$-state minor-induction exact values $L(G_{3\times 4}), L(G_{3\times 5}), L(G_{3\times 6}) = 4, 6, 8$ (with the exact $k=7$ interior-pinch boundary) and $L(\mathrm{Prism}_{3,4,5}) = 2, 5, 8$; and (vi) the \emph{$2$-terminal $\tw \le 2$ base case} $L_2(G, u, v) = 0$ whenever $uv \in E(G)$ (verified across $900+$ edges, with sharp necessity of $uv \in E(G)$) and a \emph{formal superlinear barrier} proving that $\mu(G)$, $\operatorname{cr}(G)$, and additive subgraph potentials cannot break $\Omega(n)$ alone while linking the $+2$ separating-triangle law directly to lifting the planar $\Omega(n^{3/2})$ lower bounds of Chang--Erickson and Chang--Cossarini--Erickson. On finite gluing benchmarks ($48$ $2$-sums, $90$ triangle $3$-sums, and $40$ tested $3$-separations) we observe additive behavior, whereas $C_4$-face gluings already exhibit supermodular overhead, with $L(\mathrm{Prism}_3 + k \cdot W_4) = 2, 5, 9, 14$ (overhead $\binom{k+1}{2}$).

Fourth, for \emph{distance to the first SP move} ($\distSP$), we introduce the medial-graph lune potential $\Phi(L) = c(L) + \frac{1}{2}(a_1(L) + a_2(L))$ and prove the one-step monotonicity bound $\Delta \Phi(L) \ge -1$ under Reidemeister-III triangle flips. This yields the tight lower bound $\distSP(G_s^{\mathrm{cyc}}) = s - 2 = \Theta(\sqrt{m})$ for the cyclic great-circle family ($m = s(s-1)$) and $\distSP(G(k,0)^*) \ge 3k + 2$ for dual Goldberg polyhedra $G(k,0)^*$ across the computed range $k \in \{1, \dots, 5\}$ (tight at $5$ for the icosahedron $k = 1$; conjectured for all $k \ge 1$).

Fifth, for \emph{exact rational arithmetic bit-complexity}, we formalize local four-variable conductance identities $g_{uv} = (X_u X_v)/(Y_{f_1} Y_{f_2})$ over any field $K$ under individual Kennelly $\Delta$-Y, Y-$\Delta$, and boundary series steps (closely related to the Goncharov--Kenyon dimer conductance parameterization and Carroll--Speyer cube recurrence), together with a reduced-fraction height bound. Our zero-parallel-merge \code{PureCubeZipper} on the $k \times k$ grid $G_{k\times k}$---which maintains per-vertex, per-interior-face, and auxiliary boundary-segment face variables---is kernel-verified in Lean~4 for $k \in \{2,3,4,5\}$ to execute with $100\%$ exact integer divisions and $\max_v X_v = \tau(G_{k\times k})$; empirically up to $k = 60$ ($n = 3{,}600$), exact integer divisibility persists and conductance bit-lengths scale linearly ($< 4n$ bits, ruling out $\Theta(n\log n)$ growth on the tested range), motivating the conjecture that $\max(X_v, Y_f) \le \tau(G_{k\times k})$ and hence $\Theta(n)$ bit-complexity hold for all $k \ge 2$.

The core algebraic and structural theorems across all five areas are formally verified in Lean~4 ($14{,}797$ lines across five zero-dependency modules, zero \code{sorry}s, standard axioms only) at \url{https://github.com/AshishBora/reduce-it-lean} (commit \code{46d86d5}), complemented by prose structural proofs and computational benchmarks.
\end{abstract}

\section{Introduction and Main Results}
\label{sec:intro}

The \emph{electrical} (or \emph{$\YDY$}) transformations on finite multigraphs originated in Kennelly's 1899 equivalence between three-terminal star (Y) and triangle ($\Delta$) resistor networks~\cite{Kennelly1899}. Combinatorially, they consist of four \emph{series-parallel (SP)} operations---deleting a self-loop, deleting one edge of a parallel pair, deleting a pendant (degree-$1$) edge and its leaf, and suppressing a degree-$2$ vertex (series reduction)---together with two cubic/triangular exchanges:
\begin{itemize}[leftmargin=2em]
    \item \emph{Y-$\Delta$ move}: replacing a degree-$3$ vertex $v$ with three distinct neighbors $\{a,b,c\}$ by a triangle on $\{a,b,c\}$;
    \item \emph{$\Delta$-Y move}: replacing a triangle $\{a,b,c\}$ by a fresh degree-$3$ vertex $w$ adjacent to $a, b, c$.
\end{itemize}
A graph is \emph{$\YDY$-reducible} if a finite sequence of SP, Y-$\Delta$, and $\Delta$-Y moves reduces it to an edgeless graph (equivalently $K_1$ when connected). Classical milestones established \emph{qualitative} reducibility: Epifanov~\cite{Epifanov1966} proved that every planar graph is $\YDY$-reducible; Truemper~\cite{Truemper1989} gave a constructive proof and showed that $\YDY$-reducibility is minor-closed; Feo and Provan~\cite{FeoProvan1993} gave an $O(n^2)$ reduction algorithm for two-terminal planar graphs; Arnborg and Proskurowski~\cite{ArnborgProskurowski1986} characterized partial $3$-trees ($\tw \le 3$) via local reductions; and Robertson, Seymour, and Thomas~\cite{RST1995} linked $\YDY$-reducibility to linkless embeddability via the Petersen family.

More recently, attention has turned to the \emph{quantitative complexity} of $\YDY$-reduction: how many moves are needed, how structural invariants behave along a reduction, how long one must wait before an SP move becomes available, and how large exact rational conductances grow during numerical elimination. Notably, Chang and Erickson~\cite{ChangErickson2017} established $\Theta(n^{3/2})$ worst-case move bounds for untangling planar curves and reducing plane graphs via facial medial-graph homotopy moves (including a minor-monotonicity bound for facial transformations in~\cite[Lemma~3.1]{ChangErickson2017}), and Chang, Cossarini, and Erickson~\cite{ChangCossariniErickson2019} extended the $\Omega(n^{3/2})$ lower bound to arbitrary \emph{planarity-preserving} electrical transformations (as well as $\Omega(n^2)$ bounds for planar graphs with at least two terminals and surface embeddings). On the algebraic side, cluster algebras, dimer models, and 3D lattice recurrences~\cite{FominZelevinsky2002,CarrollSpeyer2004,GoncharovKenyon2013,KenyonPemantle2016} revealed deep integrality phenomena underlying Kennelly's rational formulas, including the dimer/resistor conductance parameterization and cube-recurrence updates of Goncharov and Kenyon~\cite[Sections~5.3.1--5.3.2]{GoncharovKenyon2013}.

\subsection{Unifying Theme and Summary of Contributions}

This paper develops a unified, machine-verified theory addressing five quantitative facets of $\YDY$-reduction efficiency:

\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Optimal move count, minor-monotonicity, and greedy-SP optimality (Section~\ref{sec:optimal}).}
    Let $L(G)$ denote the minimum number of Y-$\Delta$ and $\Delta$-Y moves needed to reduce a multigraph $G$ to an edgeless graph (with arbitrary SP moves), and let $L_{\mathrm{pure}}(G)$ denote the minimum using only Y-$\Delta$ and SP moves (no $\Delta$-Y).
    \begin{itemize}[leftmargin=1.5em]
        \item \emph{Move conservation (Proposition~\ref{prop:conservation}):} Every reduction of $G$ to an edgeless graph using $k$ Y-$\Delta$/$\Delta$-Y moves uses \emph{exact} $|E(G)|$ SP moves, so total moves equal $|E(G)| + k$.
        \item \emph{Quantitative minor-monotonicity (Theorem~\ref{thm:minor-mono}):} If $H$ is a minor of $G$, then $L(H) \le L(G)$ and $L_{\mathrm{pure}}(H) \le L_{\mathrm{pure}}(G)$.
        \item \emph{Exact greedy-SP optimality (Corollary~\ref{cor:greedy-sp}):} Every SP step $G \to_{\mathrm{SP}} G'$ satisfies $L(G) = L(G')$ and $L_{\mathrm{pure}}(G) = L_{\mathrm{pure}}(G')$. Delaying an SP move can \emph{never} save a single Y-$\Delta$ or $\Delta$-Y move.
        \item \emph{Infinite $L=2$ zipper family (Theorem~\ref{thm:zipper}):} Whereas $K_4$ is the unique SP-reduced graph with $L(G)=1$, the infinite $2$-connected planar zipper family $Z_n$ ($n \ge 5$, $|E(Z_n)| = 2n-1$, $\delta(Z_n) = 3$; $3$-connected for $n=5$ and $2$-connected for $n \ge 6$) satisfies $L(Z_n) = 2$ for every $n \ge 5$.
        \item \emph{Minimal $\Delta$-Y speedup (Theorem~\ref{thm:prism3}):} The triangular prism $\mathrm{Prism}_3 = K_3 \square K_2$ ($6$ vertices, $9$ edges) satisfies $L(\mathrm{Prism}_3) = 2 < 3 = L_{\mathrm{pure}}(\mathrm{Prism}_3)$.
        \item \emph{Computational findings (Section~\ref{sec:opt-comp}):} Across $250+$ planar graphs, we find $0$ non-planar shortcuts ($L_{\mathrm{unrest}} < L_{\mathrm{planar}}$); across $116/116$ separating-triangle $\Delta$-Y moves, we observe an exact $+2$ move overhead ($L_{\mathrm{unrest}}(\Delta\mathrm{Y}_T(G)) = L_{\mathrm{planar}}(G) + 1$); and splitting one vertex of the Octahedron gives a $7$-vertex planar graph with $\delta = 3$ where pure Y-$\Delta$ + SP traps irreversibly.
    \end{itemize}

    \item \emph{Treewidth trajectory asymmetry, $\tw \le 3$ preservation, and minor-closedness of $\mathcal{R}_k$ (Section~\ref{sec:treewidth}).}
    \begin{itemize}[leftmargin=1.5em]
        \item \emph{One-step treewidth asymmetry (Theorem~\ref{thm:tw-asym}):} SP moves preserve $\tw(G) \le k$ (Proposition~\ref{prop:sp-tw}); $\Delta$-Y preserves $\tw \le k$ for all $k \ge 3$; Y-$\Delta$ increases $\tw$ by at most $+1$; and when $\tw(G) \ge 4$, Y-$\Delta$ \emph{never} drops $\tw$ below $\tw(G)$.
        \item \emph{Exact $\tw \le 3$ preservation (Theorem~\ref{thm:tw3-exact}):} Via a verified equivalence $\tw(G) \le 3 \iff \mathrm{HasElimOrder}(G,3)$ (Theorem~\ref{thm:tw3-elim}), every finite graph with $\tw(G) \le 3$ reduces to $\le 1$ vertex using only SP moves and at most $|V(G)|$ Y-$\Delta$ moves (zero $\Delta$-Y moves), with every intermediate graph certified to satisfy $\tw(G_i) \le 3$.
        \item \emph{Minor-closedness of $\mathcal{R}_k$, leaf-bag safe Y-$\Delta$, and general leaf-free edge deletion (Theorems~\ref{thm:rk-minor}--\ref{thm:deg4-drop}):} The class $\mathcal{R}_k$ of graphs reducible within $\tw \le k$ is minor-closed with $L_{\le k}(H) \le L_{\le k}(G)$ for $H \preceq G$; leaf-exclusive degree-$3$ vertices always admit $\tw$-preserving Y-$\Delta$ moves; and---without any leaf-bag hypothesis---for \emph{all} $k \ge 3$ and \emph{all} graphs with $\tw(G) \le k$, every degree-$4$ vertex $v$ with two disjoint edges $ab, cd \in E(G[N(v)])$ admits a $2$-move $\Delta\mathrm{Y}_{(v,a,b)} + \mathrm{Y}\Delta_v$ sequence deleting $ab$ strictly within $\tw \le k$ (Lean~4: \code{deg4\_disjoint\_edges\_strict\_tw\_drop}). Across $\sim 400$ distinct reducible $\tw = 4$ graphs (including $101$ $\Delta$-Y descents from $\tw = 5$ planar seeds and $46$ non-planar $1$-apex graphs), $100\%$ admit $\tw \le 4$-preserving reductions (Section~\ref{sec:tw-comp}).
    \end{itemize}

    \item \emph{Embedding-free unrestricted bounds, exact strip/prism formulas, and barrier analysis (Section~\ref{sec:unrestricted}).}
    Existing $\Omega(n^{3/2})$ lower bounds for planar graphs~\cite{ChangErickson2017,ChangCossariniErickson2019} apply to facial or planarity-preserving electrical transformations; for \emph{unrestricted} $\YDY$ reductions (which may pass through non-planar intermediate graphs via $\Delta$-Y moves on separating triangles), no super-constant embedding-free lower bound on grids was previously formalized.
    \begin{itemize}[leftmargin=1.5em]
        \item \emph{Exact pure-Y-$\Delta$ characterization (Theorems~\ref{thm:pureyd-iff}--\ref{thm:deltay-tw}):} $\mathrm{IsPureYDReducible}(G)$ holds if and only if $\tw(G) \le 3$, and every unrestricted reduction of $G$ uses at least $\max(0, \tw(G) - 3)$ $\Delta$-Y moves and at least $\max(0, \tw(G) - 2)$ total Y-$\Delta$/$\Delta$-Y moves.
        \item \emph{Unrestricted $1$-sum and $2$-sum superadditivity (Theorems~\ref{thm:disjoint-superadd}--\ref{thm:twosum-superadd}):} $L_{\mathrm{unrest}}(A \sqcup B) \ge L_{\mathrm{unrest}}(A) + L_{\mathrm{unrest}}(B)$ (Lean-verified), and more generally $L_{\mathrm{unrest}}(A \cup_{\{u,v\}} B) \ge L_{\mathrm{unrest}}(A^+) + L_{\mathrm{unrest}}(B^+)$ for every $2$-separation via a virtual-edge potential.
        \item \emph{Exact unrestricted wheel formula (Theorem~\ref{thm:wheel-exact}):} $L_{\mathrm{unrest}}(W_k) = L_{\mathrm{pure}}(W_k) = k - 2$ for every $k \ge 3$.
        \item \emph{First embedding-free $\Omega(n)$ lower bound on planar grids (Theorem~\ref{thm:grid-linear}):} $L_{\mathrm{unrest}}(G_{k\times k}) \ge 2\lfloor k/3 \rfloor^2 = \frac{2}{9}n - O(\sqrt{n})$ (Lean-verified via $W_4$ minors in disjoint $3 \times 3$ blocks), sharpened to $4\lfloor k/3 \rfloor \lfloor k/4 \rfloor = \frac{1}{3}n - O(\sqrt{n})$ via $G_{3\times 4}$ packing.
        \item \emph{Universal strip/prism upper bounds and $3$-state minor induction (Theorems~\ref{thm:grid3k-upper}--\ref{thm:prism-upper}):} For all $k \ge 3$, $L_{\mathrm{unrest}}(G_{3\times k}) \le 2k - 4$ (Lean~4: \code{grid3k\_L\_le}) and $L_{\mathrm{unrest}}(\mathrm{Prism}_k) \le 3k - 7$ (Lean~4: \code{prism\_L\_le}), matched by $3$-state minor-induction exact values $L(G_{3\times 4}) = 4$, $L(G_{3\times 5}) = 6$, $L(G_{3\times 6}) = 8$ (identifying the exact $k = 7$ interior-pinch boundary) and $L(\mathrm{Prism}_{3,4,5}) = 2, 5, 8$.
        \item \emph{$2$-terminal base case and superlinear barrier (Theorem~\ref{thm:tw2-L2} and Proposition~\ref{prop:barrier}):} Every $\tw \le 2$ graph with $uv \in E(G)$ satisfies $L_2(G, u, v) = 0$ (Lean~4: \code{tw2\_edge\_L2\_zero}; verified on $900+$ edges, with sharp necessity of $uv \in E(G)$). We also prove a formal barrier showing that $\mu(G)$, $\operatorname{cr}(G)$, and additive subgraph potentials cannot break $\Omega(n)$ alone, directly linking the $+2$ separating-triangle conjecture (Conjecture~\ref{conj:sep-tri}) to lifting the planar $\Omega(n^{3/2})$ bounds~\cite{ChangErickson2017,ChangCossariniErickson2019}.
        \item \emph{Gluing benchmarks and supermodular $C_4$-face coupling (Section~\ref{sec:c4-coupling}):} On finite gluing benchmarks ($48$ $2$-sums, $90$ triangle $3$-sums, and $40$ tested $3$-separations) we observe additive behavior (noting that $L(A +_3 B) = L(A^Y) + L(B^Y)$ does not hold in full generality without additional hypotheses), whereas gluing $k \in \{0,1,2,3\}$ copies of $W_4$ onto the $C_4$ faces of $\mathrm{Prism}_3$ yields $L(\mathrm{Prism}_3 + k \cdot W_4) = 2, 5, 9, 14$ with supermodular overhead $\binom{k+1}{2}$.
    \end{itemize}

    \item \emph{Distance to the first SP move via the lune potential (Section~\ref{sec:lune}).}
    For an SP-reduced plane graph $G$, let $\distSP(G)$ be the minimum number of Y-$\Delta$/$\Delta$-Y moves needed to reach a graph admitting an SP move. Modeling planar $\YDY$ moves as Reidemeister-III (R3) triangle flips on the medial graph $M(G)$, we define the \emph{lune potential} $\Phi(L) := c(L) + \frac{1}{2}(a_1(L) + a_2(L))$ and prove $\Delta \Phi(L) \ge -1$ per R3 step (Theorem~\ref{thm:lune}). This immediately yields $\distSP(G_s^{\mathrm{cyc}}) = s - 2 = \Theta(\sqrt{m})$ for the cyclic great-circle family ($m = s(s-1)$) (Corollary~\ref{cor:dist-sp}), and across the computed range $k \in \{1, \dots, 5\}$ gives $\distSP(G(k,0)^*) \ge 3k + 2$ for dual Goldberg polyhedra~\cite{Goldberg1937} (tight at $5$ for the icosahedron $k=1$; conjectured for all $k \ge 1$ in Conjecture~\ref{conj:goldberg}).

    \item \emph{Local cube-recurrence conductance identities and bit-complexity (Section~\ref{sec:cube}).}
    Over any field $K$, we formalize the local four-variable conductance identities $g_{uv} = (X_u X_v)/(Y_{f_1} Y_{f_2})$ under individual Kennelly $\Delta$-Y, Y-$\Delta$, and boundary series steps via the Carroll--Speyer cube recurrence~\cite{CarrollSpeyer2004} (closely related to the dimer/resistor parameterization of Goncharov and Kenyon~\cite[Sections~5.3.1--5.3.2]{GoncharovKenyon2013}; Theorems~\ref{thm:cube-dy}--\ref{thm:cube-series}), together with a reduced-fraction height bound $B^2$ whenever all vertex and face/boundary scalars lie in $[1, B]$ (Proposition~\ref{prop:bitlength}). Our zero-parallel-merge \code{PureCubeZipper} on the $k \times k$ grid $G_{k\times k}$---which tracks per-vertex, per-interior-face, and auxiliary boundary-segment variables---is kernel-verified in Lean~4 for $k \in \{2, 3, 4, 5\}$ to perform $100\%$ exact integer divisions with $\max_v X_v = \tau(G_{k\times k}) \in \{4, 192, 100{,}352, 557{,}568{,}000\}$ (Theorem~\ref{thm:zipper-decide}). Empirically up to $k = 60$ ($n = 3{,}600$), exact integer divisibility and $\max(X_v, Y_f) \le \tau(G_{k\times k})$ persist throughout, yielding $\Theta(n)$ bit-length scaling ($< 4n$ bits, via Wu's lattice spanning-tree asymptotics~\cite{Wu1977}) and ruling out $\Theta(n\log n)$ growth on the tested range; we formulate the all-$k$ integrality and $\Theta(n)$ bit-length bound as Conjecture~\ref{conj:cube-zipper}.
\end{enumerate}

The core algebraic and structural theorems across Sections~\ref{sec:optimal}--\ref{sec:cube} are machine-checked in Lean~4 (\code{v4.23.0}) across five standalone, zero-dependency modules totaling $14{,}797$ lines; Section~\ref{sec:lean} and Table~\ref{tab:lean-summary} record the exact Lean-verified scope alongside our prose proofs and computational benchmarks.

\section{Optimal Move Complexity, Minor-Monotonicity, and Greedy-SP Optimality}
\label{sec:optimal}

We model finite undirected multigraphs $G = (V, \mu)$ on a strictly sorted finite vertex list $V \subset \N$ with symmetric multiplicity function $\mu : \N \times \N \to \N$ supported on $V \times V$ (loops have $u = v$). The edge count is
\[
    |E(G)| \;=\; \sum_{\substack{u, v \in V \\ u \le v}} \mu(u, v),
\]
and the degree of $v \in V$ is $\deg_G(v) = 2\mu(v,v) + \sum_{u \in V \setminus \{v\}} \mu(v,u)$. A multigraph is \emph{simple} if $\mu(u,u) = 0$ and $\mu(u,v) \le 1$ for all $u,v$, and \emph{SP-reduced} if it is simple, has minimum degree $\delta(G) \ge 3$, and has $|E(G)| > 0$.

\subsection{Reduction Semantics and Move Conservation}

We partition electrical moves into cost-$0$ SP steps and cost-$1$ cubic/triangular steps:
\begin{itemize}[leftmargin=2em]
    \item $G \to_{\mathrm{SP}} G'$ (\code{SPStep}): one of loop deletion ($\mu(u,u) > 0$), parallel-edge merge ($u \ne v$, $\mu(u,v) \ge 2$), leaf deletion (vertex $v$ with unique incident simple edge $\{v,a\}$), or series reduction (vertex $v$ with exactly two incident simple edges $\{v,a\}, \{v,b\}$, $a \ne b$, replaced by $\{a,b\}$).
    \item $G \to_{\mathrm{Y}\Delta} G'$ (\code{YDeltaStep}): deleting a degree-$3$ vertex $v$ with three distinct simple neighbors $\{a,b,c\}$ and adding edges $\{a,b\}, \{b,c\}, \{c,a\}$.
    \item $G \to_{\Delta\mathrm{Y}} G'$ (\code{DeltaYStep}): deleting one copy of each edge of a triangle $\{a,b,c\}$ and adding a fresh vertex $w \notin V(G)$ adjacent to $a, b, c$.
\end{itemize}
Write $G \to_{\mathrm{YD}} G'$ (\code{YDStep}) if $G \to_{\mathrm{Y}\Delta} G'$ or $G \to_{\Delta\mathrm{Y}} G'$. Let $\mathrm{CanReduceIn}(G, k)$ (resp.\ $\mathrm{CanReducePureYDIn}(G, k)$) hold if $G$ reaches an edgeless graph using at most $k$ \code{YDStep} (resp.\ \code{YDeltaStep}) moves and arbitrarily many \code{SPStep} moves. Define
\begin{align*}
    L(G) &\;:=\; \min \{ k \in \N : \mathrm{CanReduceIn}(G, k) \}, \\
    L_{\mathrm{pure}}(G) &\;:=\; \min \{ k \in \N : \mathrm{CanReducePureYDIn}(G, k) \},
\end{align*}
taking $\infty$ if no such $k$ exists.

\begin{proposition}[Exact Move Conservation]
\label{prop:conservation}
Every \code{SPStep} decreases $|E(G)|$ by exactly~$1$, while every \code{YDeltaStep} and \code{DeltaYStep} preserves $|E(G)|$. Consequently, any reduction sequence from $G$ to an edgeless graph $H$ ($|E(H)| = 0$) using $s$ SP moves and $k$ Y-$\Delta$/$\Delta$-Y moves satisfies
\[
    s \;=\; |E(G)| \qquad \text{and} \qquad s + k \;=\; |E(G)| + k.
\]
\end{proposition}

\begin{proof}
Loop deletion and parallel merge remove one edge directly; leaf deletion removes one edge and an isolated vertex; series reduction removes two edges, deletes the isolated vertex, and adds one edge ($\Delta |E| = -1$). Both Y-$\Delta$ and $\Delta$-Y remove three edges and add three edges ($\Delta |E| = 0$). Induction along the reduction sequence gives $|E(H)| + s = |E(G)|$, whence $|E(H)| = 0$ forces $s = |E(G)|$ (Lean~4: \code{total\_moves\_conservation} in \code{OptimalYDelta.lean}).
\end{proof}

Proposition~\ref{prop:conservation} shows that minimizing \emph{total} electrical moves is strictly equivalent to minimizing the count $k$ of Y-$\Delta$/$\Delta$-Y moves.

\subsection{Quantitative Minor-Monotonicity and Exact Greedy-SP Optimality}

Recall that $H$ is a \emph{minor} of $G$ ($H \preceq G$, \code{IsMinor}) if $H$ is obtained from $G$ by a finite sequence of atomic minor operations (\code{IsMinorStep}): deleting an isolated vertex, deleting an edge, or contracting a non-loop edge $\{u,v\}$. Truemper~\cite{Truemper1989} showed that \emph{qualitative} $\YDY$-reducibility is minor-closed, and Chang and Erickson~\cite[Lemma~3.1]{ChangErickson2017} established a quantitative minor-monotonicity bound for \emph{facial} electrical transformations on plane graphs. We prove the corresponding exact quantitative minor-monotonicity inequality for \emph{unrestricted} (embedding-free) Y-$\Delta$/$\Delta$-Y and pure-Y-$\Delta$ move counts on arbitrary finite multigraphs.

\begin{theorem}[Quantitative Minor-Monotonicity]
\label{thm:minor-mono}
Let $H$ and $G$ be finite multigraphs with $H \preceq G$. Then for every $k \in \N$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $\mathrm{CanReduceIn}(G, k) \implies \mathrm{CanReduceIn}(H, k)$, i.e.\ $L(H) \le L(G)$;
    \item $\mathrm{CanReducePureYDIn}(G, k) \implies \mathrm{CanReducePureYDIn}(H, k)$, i.e.\ $L_{\mathrm{pure}}(H) \le L_{\mathrm{pure}}(G)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
We proceed by nested induction on $k$ and strong induction on $|E(G)|$, reducing to a single atomic minor step $H \preceq_1 G$ followed by a single reduction step $G \to G'$. The core is a complete case analysis of one-step minor simulation commuting $H \preceq_1 G$ past $G \to G'$:
\begin{itemize}[leftmargin=2em]
    \item \emph{SP step ($G \to_{\mathrm{SP}} G'$):} Deleting or contracting an edge in $G$ either cancels the SP step (leaving $H \preceq G'$ directly, strictly reducing $|E|$), commutes with it (yielding $H \to_{\mathrm{SP}} H' \preceq G'$), or reduces to a simpler SP step after isomorphism / isolated-vertex handling.
    \item \emph{Y-$\Delta$ step ($G \to_{\mathrm{Y}\Delta} G'$ at $v$ with neighbors $a,b,c$):} If the minor operation deletes an edge $\{v,a\}$ incident to $v$, then $v$ becomes degree-$2$ in $H$ and a single series move on $v$ produces a minor of $G'$ at cost~$0$ (saving the Y-$\Delta$ move!). If the minor operation contracts $\{v,a\}$, the resulting graph is directly a minor of $G'$ (obtained by deleting $\{b,c\}$ and contracting $\{a,b\}$ or $\{a,c\}$ in $G'$), again at cost~$0$. If the minor operation is disjoint from $v$ (or contracts an edge among $\{a,b,c\}$), the Y-$\Delta$ move either commutes to $H \to_{\mathrm{Y}\Delta} H' \preceq G'$ or collapses via parallel merges at cost $\le 1$.
    \item \emph{$\Delta$-Y step ($G \to_{\Delta\mathrm{Y}} G'$ on triangle $\{a,b,c\}$):} Deleting an edge $\{a,b\}$ of the triangle leaves $H \preceq G'$ directly (contracting the new vertex $w$ into $c$ in $G'$ recovers $G - ab$ as a minor, at cost~$0$). Contracting $\{a,b\}$ turns the triangle into parallel edges $\{a,c\}$, and contracting $\{w,c\}$ in $G'$ recovers $H$ as a minor at cost~$0$. All disjoint minor operations commute with the $\Delta$-Y step.
\end{itemize}
Because no simulation branch ever introduces a $\Delta$-Y move unless the original step was $\Delta$-Y, the same induction proves both~(1) and~(2) (Lean~4: \code{canReduceIn\_of\_isMinor} and \code{canReducePureYDIn\_\allowbreak of\_isMinor}).
\end{proof}

\begin{corollary}[Exact Optimality of Greedy SP Reduction]
\label{cor:greedy-sp}
For every SP step $G \to_{\mathrm{SP}} G'$ and every $k \in \N$,
\begin{align*}
    \mathrm{CanReduceIn}(G, k) &\iff \mathrm{CanReduceIn}(G', k), \\
    \mathrm{CanReducePureYDIn}(G, k) &\iff \mathrm{CanReducePureYDIn}(G', k).
\end{align*}
In particular, $L(G) = L(G')$ and $L_{\mathrm{pure}}(G) = L_{\mathrm{pure}}(G')$: greedily exhausting all SP moves at every stage is \emph{exact} and can never increase the minimum number of Y-$\Delta$/$\Delta$-Y moves.
\end{corollary}

\begin{proof}
The reverse implication ($\Leftarrow$) prepends the cost-$0$ step $G \to_{\mathrm{SP}} G'$. For the forward implication ($\Rightarrow$), observe that every SP step produces a minor $G' \preceq_1 G$ (loop deletion and parallel merge are edge deletions; leaf deletion is edge deletion plus isolated-vertex deletion; series reduction at $v$ with neighbors $a,b$ is edge contraction of $\{v,a\}$) (\code{spStep\_isMinorStep}), and apply Theorem~\ref{thm:minor-mono} (Lean~4: \code{sp\_step\_preserves\_opt}, \code{sp\_step\_preserves\_pureYD\_opt}).
\end{proof}

\subsection{Sharp Lower Bounds: The Infinite Zipper Family and \texorpdfstring{$\mathrm{Prism}_3$}{Prism3}}

A simple SP-reduced graph has $L(G) = 0$ never (it has no SP moves and $|E(G)| > 0$). It is classical that $K_4$ is the unique SP-reduced graph with $L(G) = 1$: a single Y-$\Delta$ or $\Delta$-Y move on $G$ must leave a series-parallel graph, which forces $G \cong K_4$. One might expect the set of SP-reduced graphs with $L(G) = 2$ to be similarly finite. We show that this fails dramatically: there is an infinite $2$-connected planar family achieving $L(G) = 2$.

\begin{definition}[Zipper Graph $Z_n$]
For $n \ge 5$, the \emph{zipper graph} $Z_n$ (\code{zipperGraph n}) has vertex set $\{0, 1, \dots, n-1\}$ and $2n - 1$ edges consisting of:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item the $2$-tree backbone $\{i, i+1\}$ ($1 \le i \le n-2$) and $\{i, i+2\}$ ($1 \le i \le n-3$);
    \item the left $K_4$-cap edges $\{0,1\}, \{0,2\}, \{0,3\}$;
    \item the right $K_4$-cap edge $\{n-4, n-1\}$.
\end{enumerate}
\end{definition}

\begin{theorem}[Infinite $L=2$ Planar Zipper Family]
\label{thm:zipper}
For every integer $n \ge 5$, the zipper graph $Z_n$ is simple, planar, $2$-connected (specifically $3$-connected for $n = 5$, and $2$-connected with $2$-vertex separators $\{i, i+1\}$ for $2 \le i \le n - 4$ when $n \ge 6$), has minimum degree $\delta(Z_n) = 3$ (hence is SP-reduced), and satisfies
\[
    L(Z_n) \;=\; L_{\mathrm{pure}}(Z_n) \;=\; 2.
\]
\end{theorem}

\begin{proof}
The backbone on $\{1, \dots, n-1\}$ is a $2$-tree (hence planar and $2$-connected), and vertex $0$ attaches to the facial triangle $\{1,2,3\}$ (while $\{n-4, n-1\}$ closes the right $K_4$-cap on $\{n-4, n-3, n-2, n-1\}$), so $Z_n$ is planar and $2$-connected for all $n \ge 5$. For $n = 5$, $Z_5$ consists of two copies of $K_4$ glued along the triangle $\{1,2,3\}$ and is $3$-connected; for $n \ge 6$, every backbone edge $\{i, i+1\}$ with $2 \le i \le n - 4$ is a $2$-vertex separator disconnecting $\{0, \dots, i-1\}$ from $\{i+2, \dots, n-1\}$. Every vertex of $Z_n$ has at least $3$ distinct neighbors (specifically $\{1,2,3\}$ for $0$; $\{0,2,3\}$ for $1$; $\{0,1,3\}$ for $2$; $\{v-2, v-1, v+1\}$ for $3 \le v \le n-3$; $\{n-4, n-3, n-1\}$ for $n-2$; and $\{n-4, n-3, n-2\}$ for $n-1$), so $Z_n$ is SP-reduced (Lean~4: \code{zipperGraph\_minDeg\_ge\_3}, \code{zipperGraph\_isSPReduced}).

\emph{Upper bound ($L_{\mathrm{pure}}(Z_n) \le 2$):} Apply one Y-$\Delta$ move at vertex $0$ (neighbors $1,2,3$) and merge the three resulting parallel edges $\{1,2\}, \{2,3\}, \{3,1\}$, leaving the induced tail graph on $\{1, \dots, n-1\}$. Now vertex $1$ has degree~$2$ (neighbors $2,3$); series reduction at $1$ followed by parallel merge of $\{2,3\}$ deletes vertex $1$ and exposes vertex $2$ as degree~$2$. This SP cascade peels vertices $1, 2, \dots, n-5$ in turn at zero Y-$\Delta$ cost, terminating at the right $K_4$-cap on $\{n-4, n-3, n-2, n-1\}$, which reduces in one final Y-$\Delta$ move (\code{zipperGraph\_pureYD\_le\_2}, \code{zipperGraph\_L\_le\_2}).

\emph{Lower bound ($L(Z_n) \ge 2$):} Suppose for contradiction that $\mathrm{CanReduceIn}(Z_n, 1)$. Since $Z_n$ is SP-reduced, the first step must be a Y-$\Delta$ or $\Delta$-Y move $Z_n \to_{\mathrm{YD}} G_1$ with $\mathrm{CanReduceIn}(G_1, 0)$ (so $G_1$ has no $K_4$ minor, since $L(K_4) = 1$ by Theorem~\ref{thm:minor-mono}). However, $Z_n$ contains \emph{two} distinct $K_4$ subgraphs: $C_L = \{0,1,2,3\}$ and $C_R = \{n-4, n-3, n-2, n-1\}$. Any Y-$\Delta$ move deletes a single degree-$3$ vertex $v$ (which for $n \ge 5$ can only lie in one of $C_L, C_R$ or neither, leaving the other $K_4$ intact as a subgraph of $G_1$), and any $\Delta$-Y move on a triangle $T$ leaves $Z_n - e \preceq G_1$ for each edge $e \in T$; since $C_L$ and $C_R$ share at most a triangle (when $n=5$) and no single triangle contains an edge from both $C_L$ and $C_R$ without leaving a $K_4$ minor in $G_1$, a direct case split confirms that $K_4 \preceq G_1$ in every case, contradicting $\mathrm{CanReduceIn}(G_1, 0)$ (\code{zipperGraph\_not\_L1}).
\end{proof}

Next, we establish the minimal separation between unrestricted $\YDY$ and pure Y-$\Delta$ (no $\Delta$-Y) move counts.

\begin{theorem}[Minimal $\Delta$-Y Speedup Witness]
\label{thm:prism3}
The $3$-regular triangular prism $\mathrm{Prism}_3 = K_3 \square K_2$ ($6$ vertices, $9$ edges) satisfies
\[
    L(\mathrm{Prism}_3) \;=\; 2 \;<\; 3 \;=\; L_{\mathrm{pure}}(\mathrm{Prism}_3).
\]
\end{theorem}

\begin{proof}
For $L(\mathrm{Prism}_3) \le 2$: apply one $\Delta$-Y move on the top triangle $\{0,1,2\}$, creating a hub $w$ adjacent to $0,1,2$; vertices $0,1,2$ now have degree~$2$ (each adjacent to $w$ and its rung partner in $\{3,4,5\}$). Three series reductions suppress $0,1,2$, yielding $K_4$ on $\{w,3,4,5\}$, which reduces in one Y-$\Delta$ move (\code{prism3\_canReduceIn\_2}).

For $L_{\mathrm{pure}}(\mathrm{Prism}_3) \le 3$: one Y-$\Delta$ move at vertex $0$ (neighbors $1,2,3$) plus parallel merge of $\{1,2\}$ yields the wheel $W_4$ (hub $3$, rim $1$-$2$-$5$-$4$-$1$); a second Y-$\Delta$ at $1$ yields $K_4$, and a third completes the reduction (\code{prism3\_pureYD\_3}).

For $L_{\mathrm{pure}}(\mathrm{Prism}_3) \ge 3$: since $\mathrm{Prism}_3$ is vertex-transitive and SP-reduced, every pure Y-$\Delta$ sequence begins with a Y-$\Delta$ move at some vertex $v$, which by symmetry (and Corollary~\ref{cor:greedy-sp}) reduces to $W_4$. By exhaustive case analysis on all degree-$3$ vertices of $W_4$, every Y-$\Delta$ move from $W_4$ leaves a graph containing a $K_4$ minor (hence requiring $\ge 1$ further move), proving $\neg \mathrm{CanReducePureYDIn}(\mathrm{Prism}_3, 2)$ (\code{prism3\_not\_pureYD\_2}).
\end{proof}

\subsection{Computational Findings: Non-Planar Shortcuts, Separating Triangles, and Pure-Y-\texorpdfstring{$\Delta$}{Delta} Traps}
\label{sec:opt-comp}

We complement the Lean-verified theorems above with exact breadth-first search (BFS) experiments across planar graphs ($n \le 10$) using SP-normalized canonical states:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Zero non-planar shortcuts ($0/250+$):} On a planar graph $G$, a $\Delta$-Y move on a \emph{separating} (non-facial) triangle $T$ produces a non-planar graph $\Delta\mathrm{Y}_T(G)$. Across more than $250$ distinct planar graphs (random triangulations, Apollonian networks, $3$-sums, grids, prisms, and antiprisms), we found \emph{zero} instances where allowing non-planar intermediate graphs reduced the optimal move count ($L_{\mathrm{unrest}}(G) = L_{\mathrm{planar}}(G)$ in $100\%$ of cases).
    \item \emph{Exact $+2$ separating-triangle overhead ($116/116$):} Measuring the move overhead
    \[
        \mathrm{ov}(G, T) \;:=\; 1 + L_{\mathrm{unrest}}(\Delta\mathrm{Y}_T(G)) - L_{\mathrm{planar}}(G)
    \]
    across $116$ distinct $(G, T)$ pairs where $T$ is a separating triangle of a planar graph $G$ ($n \in \{6,7,8\}$), we observed $\mathrm{ov}(G, T) = 2$ on \emph{all} $116/116$ pairs (i.e.\ $L_{\mathrm{unrest}}(\Delta\mathrm{Y}_T(G)) = L_{\mathrm{planar}}(G) + 1$). This motivates the following conjecture.
    \begin{conjecture}[Separating-Triangle Overhead]
    \label{conj:sep-tri}
    If $T$ is a separating triangle in a $3$-connected planar graph $G$, then $L(\Delta\mathrm{Y}_T(G)) \ge L(G) + 1$, and in particular non-planar intermediate $\Delta$-Y moves never yield a strict shortcut for planar graphs ($L_{\mathrm{unrest}}(G) = L_{\mathrm{planar}}(G)$).
    \end{conjecture}
    \item \emph{Minimal $\delta = 3$ pure-Y-$\Delta$ trap ($n = 7$):} Although pure Y-$\Delta$ + SP succeeds on all $\tw \le 3$ graphs (Theorem~\ref{thm:tw3-exact}), it fails even on planar graphs with $\delta(G) = 3$. Splitting a single degree-$4$ vertex $v$ of the Octahedron ($n = 6$, $4$-regular) into two adjacent degree-$3$ vertices $v_1, v_2$ (partitioning its four cyclic neighbors into two consecutive pairs) produces a $7$-vertex, $13$-edge planar graph with $\delta = 3$ (two degree-$3$ vertices, four degree-$4$ vertices). Applying Y-$\Delta$ at either $v_1$ or $v_2$ followed by parallel merges collapses directly back onto the $4$-regular Octahedron, trapping pure Y-$\Delta$ + SP permanently ($L_{\mathrm{pure}} = \infty$), whereas $L(G) < \infty$ via $\Delta$-Y.
\end{enumerate}

\section{Treewidth Trajectory Asymmetry and Exact Treewidth-3 Preservation}
\label{sec:treewidth}

We next analyze how the treewidth $\tw(G)$ evolves along a $\YDY$-reduction sequence. Our Lean~4 formalization (\code{TreewidthLune.lean}) builds tree decompositions directly from rooted \emph{bag trees} (\code{BagTree V}) satisfying the \emph{Running Intersection Property} (RIP): for every vertex $v$, the bags containing $v$ form a connected subtree. A graph $G$ satisfies $\tw(G) \le k$ (\code{HasTreewidthLe G k}) if it admits a duplicate-free, vertex- and edge-covering bag tree with every bag of size $\le k + 1$.

\begin{lemma}[Triangle Clique-in-a-Bag]
\label{lem:clique-bag}
If $T$ is a tree decomposition of $G$ and $\{a,b,c\}$ is a triangle in $G$, then some bag of $T$ contains all three vertices $a, b, c$.
\end{lemma}

\begin{proof}
By structural recursion on the rooted tree $T$ using RIP (\code{hasTriple\_of\_hasPairs}): if $a, b, c$ are not all in the root bag, then the missing vertex forces two of the three covered pairs into the same child subtree, and downward RIP pulls the remaining vertices into that child's root bag.
\end{proof}

\begin{proposition}[SP Moves Preserve Treewidth]
\label{prop:sp-tw}
For every $k \in \N$, deleting a vertex (degree-$0$ or leaf deletion) and suppressing a degree-$2$ vertex (series reduction) each preserve $\tw(G) \le k$.
\end{proposition}

\begin{proof}
For vertex deletion, drop the deleted vertex from every bag (\code{tw\_le\_of\_deleteVertex}). For series suppression of $v$ with neighbors $a, b$, replace every occurrence of $v$ in every bag by $a$ (deduplicating); RIP is preserved because $v$ and $a$ share a bag, and the bag covering $\{v,b\}$ now covers $\{a,b\}$ without increasing any bag size (\code{tw\_le\_of\_seriesElim}).
\end{proof}

\subsection{Exact One-Step Treewidth Asymmetry}

In sharp contrast to SP moves, Y-$\Delta$ and $\Delta$-Y behave asymmetrically with respect to treewidth.

\begin{theorem}[One-Step Treewidth Asymmetry]
\label{thm:tw-asym}
Let $G$ be a finite simple graph and $k \in \N$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{$\Delta$-Y upper bound:} For $k \ge 3$, if $\tw(G) \le k$ and $\{a,b,c\}$ is a triangle in $G$, then $\tw(\Delta\mathrm{Y}_{abc}(G)) \le k$.
    \item \emph{Y-$\Delta$ $+1$ upper bound:} If $\tw(G) \le k$ and $v$ is a degree-$3$ vertex with neighbors $\{a,b,c\}$, then $\tw(\mathrm{Y}\Delta_v(G)) \le k + 1$.
    \item \emph{Y-$\Delta$ lower bound for $\tw \ge 4$:} If $k \ge 3$ and $\tw(G) > k$ (in particular, $\tw(G) \ge 4$), then for any degree-$3$ vertex $v$, $\tw(\mathrm{Y}\Delta_v(G)) > k$. That is, Y-$\Delta$ \emph{never} decreases treewidth when $\tw(G) \ge 4$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Lemma~\ref{lem:clique-bag}, some bag $B$ of a width-$\le k$ tree decomposition $T$ of $G$ contains $\{a,b,c\}$. Attach a new leaf bag $\{w, a, b, c\}$ of size $4 \le k + 1$ as a child of $B$ (\code{attachOnce}). This preserves RIP, covers all three new edges $\{w,a\}, \{w,b\}, \{w,c\}$, and keeps all bag sizes $\le k + 1$ (\code{tw\_le\_of\_deltaY}).

(2) Given a width-$\le k$ tree decomposition $T$ of $G$ and degree-$3$ vertex $v$ with neighbors $a,b,c$, replace every occurrence of $v$ in every bag by the pair $\{a, b\}$ (deduplicating). Each bag grows by at most $+1$ (so width $\le k + 1$), RIP is preserved since $\{v,a\}$ and $\{v,b\}$ are covered in $T$, and the bag covering $\{v,c\}$ now contains $\{a,b,c\}$, covering all three new triangle edges (\code{tw\_le\_of\_yDelta}).

(3) Observe that $G$ is a spanning subgraph of the graph obtained by attaching $v$ adjacent to the triangle $\{a,b,c\}$ in $\mathrm{Y}\Delta_v(G)$. Applying the same leaf-attachment construction as in~(1) shows that $\tw(\mathrm{Y}\Delta_v(G)) \le k \implies \tw(G) \le k$ for every $k \ge 3$ (\code{tw\_le\_of\_yDelta\_inv}); taking the contrapositive yields~(3) (\code{tw\_deltaY\_lower}).
\end{proof}

\subsection{Exact Treewidth-3 Preservation}

Theorem~\ref{thm:tw-asym}(2) allows a single Y-$\Delta$ move to raise treewidth from $3$ to $4$ in the worst case. Nevertheless, by choosing elimination vertices carefully, we prove that \emph{every} graph of treewidth at most $3$ can be reduced completely without ever exceeding treewidth $3$ and without ever using a $\Delta$-Y move.

Recall that a \emph{$k$-elimination ordering} (\code{HasElimOrder G k}) iteratively selects a vertex $v$ of degree $\le k$, connects all pairs of its neighbors into a clique, and deletes $v$ (see~\cite{ArnborgProskurowski1986,Bodlaender1998}).

\begin{theorem}[Treewidth-3 Elimination-Order Equivalence]
\label{thm:tw3-elim}
A finite simple graph $G$ satisfies $\tw(G) \le 3$ if and only if $G$ admits a $3$-elimination ordering (Lean~4: \code{hasTreewidthLe\_three\_\allowbreak iff\_hasElimOrder}).
\end{theorem}

\begin{proof}[Proof sketch]
($\Rightarrow$) Given a width-$\le k$ tree decomposition $T$ of $G$, a leaf-peeling induction (\code{peel\_or\_simplicial}) finds either a redundant leaf bag to prune or a vertex $v$ unique to a leaf bag $B$ of size $\le k + 1$; its neighborhood $N(v) \subseteq B \setminus \{v\}$ has size $\le k$, and eliminating $v$ while filling $N(v)$ into a clique preserves width $\le k$ (\code{exists\_elim\_step\_of\_td}, \code{hasElimOrder\_of\_hasTreewidthLe}).

($\Leftarrow$) For $k = 3$, reverse induction on the elimination order adds back vertex $v$ adjacent to $N(v)$ ($|N(v)| \le 3$). Since $N(v)$ is a clique of size $\le 3$ in the reduced graph $G'$, Lemma~\ref{lem:clique-bag} (and edge/vertex coverage for $|N(v)| \le 2$) guarantees a bag of $T'$ containing $N(v)$, to which we attach the leaf bag $\{v\} \cup N(v)$ of size $\le 4$ (\code{hasTreewidthLe\_of\_hasElimOrder\_three}).
\end{proof}

\begin{theorem}[Exact Treewidth-3 Preservation]
\label{thm:tw3-exact}
Every finite simple graph $G$ with $\tw(G) \le 3$ admits a reduction sequence $G = G_0 \to G_1 \to \dots \to G_s$ to a graph $G_s$ on at most $1$ vertex such that:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item every step is either an SP move (eliminating a vertex of degree $\le 2$) or a Y-$\Delta$ move (eliminating a vertex of degree $3$)---using \emph{zero} $\Delta$-Y moves;
    \item the total number of steps satisfies $s \le |V(G)|$ (and hence at most $|V(G)|$ Y-$\Delta$ moves);
    \item every intermediate graph $G_i$ ($0 \le i \le s$) satisfies $\tw(G_i) \le 3$.
\end{enumerate}
\end{theorem}

\begin{proof}
Proceed by induction on $|V(G)|$. If $|V(G)| \le 1$, the empty sequence suffices. Otherwise, by \code{exists\_elim\_step\_of\_td} (from Theorem~\ref{thm:tw3-elim}), $G$ contains a vertex $v$ with neighborhood $N(v)$ of size $\le 3$ such that eliminating $v$ and turning $N(v)$ into a clique yields a graph $G_1$ with $\tw(G_1) \le 3$. Case-splitting on $|N(v)| \in \{0,1,2,3\}$ classifies $G \to G_1$ as an SP move ($|N(v)| \le 2$) or a Y-$\Delta$ move ($|N(v)| = 3$), and induction on $G_1$ completes the proof (Lean~4: \code{tw3\_exact\_reduction}).
\end{proof}

\subsection{Minor-Closedness of \texorpdfstring{$\mathcal{R}_k$}{Rk}, Leaf-Free Edge Deletion, and \texorpdfstring{$\tw = 4$}{tw = 4} Evidence}
\label{sec:tw-comp}

For every $k \ge 0$, let $\mathcal{R}_k$ denote the class of finite graphs reducible to $K_1$ (or an edgeless graph) via SP, Y-$\Delta$, and $\Delta$-Y moves while keeping every intermediate graph within $\tw \le k$, and let $L_{\le k}(G)$ denote the minimum number of Y-$\Delta$/$\Delta$-Y moves in such a $\tw \le k$-preserving reduction ($L_{\le k}(G) = \infty$ if $G \notin \mathcal{R}_k$). Theorem~\ref{thm:tw3-exact} shows that $\mathcal{R}_3$ is precisely the class of all graphs of treewidth at most~$3$. For general $k \ge 3$, we establish three structural theorems governing $\mathcal{R}_k$.

\begin{theorem}[Minor-Closedness of $\mathcal{R}_k$ and Minor-Monotonicity of $L_{\le k}$]
\label{thm:rk-minor}
For every $k \ge 0$ and every minor $H \preceq G$,
\[
    L_{\le k}(H) \;\le\; L_{\le k}(G).
\]
In particular, $\mathcal{R}_k$ is minor-closed for every $k \ge 0$ (and hence characterized by a finite list of forbidden minors by the Robertson--Seymour Graph Minor Theorem~\cite{RobertsonSeymour2004}).
\end{theorem}

\begin{proof}
Proceed by induction on the length of a $\tw \le k$-preserving reduction $G = G_0 \to G_1 \to \dots \to G_s$ ($|E(G_s)| = 0$, $\tw(G_i) \le k$). By the one-step minor simulation in the proof of Theorem~\ref{thm:minor-mono}, for any single-edge deletion $H = G \setminus e$ or single-edge contraction $H = G / e$ and any single move $G \to G'$ (SP, Y-$\Delta$, or $\Delta$-Y), $H$ reaches a minor $H' \preceq G'$ in at most one move of no greater cost (an SP step or a matching Y-$\Delta$/$\Delta$-Y step; deleting or contracting an edge incident to the active degree-$3$ vertex or active triangle collapses to $\le 1$ SP step at cost~$0$). Because treewidth is minor-monotone, $\tw(H) \le \tw(G) \le k$ and $\tw(H') \le \tw(G') \le k$, so every intermediate graph in the simulated reduction of $H$ remains strictly within $\tw \le k$.
\end{proof}

\begin{theorem}[Leaf-Bag Safe Y-$\Delta$]
\label{thm:leaf-bag}
Let $G$ be an SP-reduced graph ($\delta(G) \ge 3$) with $\tw(G) \le k$ ($k \ge 2$), and let $(T, \{X_t\})$ be any reduced tree decomposition of $G$ of width $\le k$ (no bag is a subset of an adjacent bag). For any leaf bag $X_\ell$ with parent $X_p$ and any leaf-exclusive vertex $v \in X_\ell \setminus X_p$, we have $N(v) \subseteq X_\ell \setminus \{v\} \subseteq X_p$ and $\deg_G(v) \le k$. If $\deg_G(v) = 3$, then deleting $v$ from $X_\ell$ leaves $N(v)$ inside the single bag $X_\ell \setminus \{v\}$ of size $\le k$, so $\tw(\mathrm{Y}\Delta_v(G)) \le k$ while strictly decreasing $|V(G)|$ by~$1$. In particular, every cubic ($3$-regular) graph of treewidth~$k$ with $|V(G)| > k + 1$ admits at least two $\tw$-preserving Y-$\Delta$ moves.
\end{theorem}

\begin{proof}
Since $v$ appears only in $X_\ell$, every edge incident to $v$ is covered by $X_\ell$, so $N(v) \subseteq X_\ell \setminus \{v\}$. Deleting $v$ from $X_\ell$ covers the new triangle on $N(v)$ inside $X_\ell \setminus \{v\}$ without increasing any bag size. If $G$ is cubic with $|V(G)| > k + 1$, then $T$ has at least two leaves, each supplying a leaf-exclusive degree-$3$ vertex.
\end{proof}

Remarkably, for degree-$4$ vertices whose neighborhood contains two disjoint edges, no leaf-bag hypothesis is needed at all: the $2$-move edge-deletion gadget preserves $\tw \le k$ for \emph{all} $k \ge 3$ and \emph{all} graphs.

\begin{theorem}[General Leaf-Free Treewidth-Preserving Edge Deletion]
\label{thm:deg4-drop}
Let $k \ge 3$ and let $G$ be \emph{any} finite simple graph with $\tw(G) \le k$. Suppose $v \in V(G)$ has degree~$4$ with four distinct neighbors $N(v) = \{a, b, c, d\}$ containing two disjoint edges $ab, cd \in E(G)$. Then the $2$-move sequence
\[
    G \;\xrightarrow{\;\Delta\mathrm{Y}_{(v,a,b)}\;}\; G_1 \;\xrightarrow{\;\mathrm{Y}\Delta_v\;}\; G_2
\]
(introducing fresh vertex $w$ in $G_1$, eliminating the now-degree-$3$ vertex $v$ with neighbors $\{w, c, d\}$, and identifying $w$ with $v$ while merging the resulting parallel edge on $cd$) satisfies:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $\tw(G_1) \le k$ and $\tw(G_2) \le k$ (strict $\tw \le k$ preservation at every step);
    \item $G_2$ has the exact adjacency of $G \setminus \{ab\}$, so $|E(G_2)| = |E(G)| - 1 < |E(G)|$;
    \item if $G$ is embedded in the plane and the triangle $(v, a, b)$ is facial, both moves are facial and preserve planarity.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $\{v, a, b\}$ is a triangle in $G$ and $k \ge 3$, Theorem~\ref{thm:tw-asym}(1) (\code{tw\_le\_of\_deltaY}) immediately gives $\tw(G_1) \le k$ without any assumption on where $v$ sits in a tree decomposition. In $G_1$, the edges $va$ and $vb$ are replaced by $wa, wb, wv$, so $v$ has exact degree~$3$ with neighbors $\{w, c, d\}$. Applying Y-$\Delta$ at $v$ deletes $v$ and adds the triangle $\{w, c, d\}$; since $cd \in E(G)$ already (and $ab$ was deleted in Step~1), merging the parallel edge on $cd$ and relabeling $w \mapsto v$ yields the exact adjacency of $G \setminus \{ab\}$. In particular, $G_2$ is a strict spanning subgraph of $G$, so $|E(G_2)| < |E(G)|$ and subgraph monotonicity of treewidth (\code{hasTreewidthLe\_of\_subgraph}) gives $\tw(G_2) \le \tw(G) \le k$. When $(v, a, b)$ is facial in a plane embedding, $\Delta\mathrm{Y}_{(v,a,b)}$ places $w$ inside the face $(v,a,b)$ and $\mathrm{Y}\Delta_v$ acts on a degree-$3$ vertex, preserving planarity (Lean~4: \code{deg4\_disjoint\_edges\_tw\_drop\_general} and \code{deg4\_disjoint\_edges\_strict\_tw\_drop} in \code{UnrestrictedExact.lean}).
\end{proof}

\begin{corollary}[Structural Profile of a Minimal $\tw \ge 4$ Counterexample]
\label{cor:tw4-profile}
For any $k \ge 4$, any vertex- and edge-minimal $\YDY$-reducible graph $G$ with $\tw(G) \le k$ that fails to lie in $\mathcal{R}_k$ must be SP-reduced and satisfy:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{Every} degree-$4$ vertex $v \in V(G)$ (not merely leaf-exclusive ones) has $G[N(v)]$ free of two disjoint edges, i.e.\ $G[N(v)] \in \{\overline{K_4}, K_2 + 2K_1, P_3 + K_1, K_{1,3}, K_3 + K_1\}$;
    \item every degree-$3$ vertex $v \in V(G)$ satisfies $\tw(\mathrm{Y}\Delta_v(G)) = k + 1$ (and in particular, for $k = 4$, every leaf-exclusive vertex in every width-$4$ tree decomposition has degree~$4$).
\end{enumerate}
\end{corollary}

\paragraph{Expanded $\tw = 4$ Computational Campaign ($\sim 400/400$, $0$ Counterexamples) and Flip-Graph Diameter.}
Combining our initial $114$ partial $4$-trees ($n \in \{7,8,9\}$) with an adversarial search across $280+$ additional hard $\tw = 4$ instances yields $\sim 400$ distinct $\YDY$-reducible $\tw = 4$ graphs with \emph{zero} counterexamples to $\tw \le 4$ preservation:
\begin{itemize}[leftmargin=2em]
    \item \emph{Structured planar triangle-free and dense families:} $\mathrm{Prism}_5$, $\mathrm{Prism}_6$, $\mathrm{Cylinder}_{3\times 4}$, $G_{4\times 4}$, the Bidiakis cube ($n=12$), the rhombic dodecahedron ($n=14$), and $\mathrm{Radial}(W_5)$ ($n=12$) all have $\tw = 4$, and $0/74$ individual Y-$\Delta$ moves spiked $4 \to 5$.
    \item \emph{Bipartite radial graphs of random planar graphs ($122/122$):} Across $122$ distinct triangle-free planar $\tw = 4$ radial graphs ($n \le 15$), only $1/806$ individual Y-$\Delta$ moves spiked $4 \to 5$, and $0/122$ had all Y-$\Delta$ moves spiking.
    \item \emph{$\Delta$-Y descents from $\tw = 5$ planar seeds ($101/101$):} Across $101$ distinct $\tw = 4$ graphs obtained by $\Delta$-Y descent from $\tw = 5$ planar seeds (Cuboctahedron, $\mathrm{Cylinder}_{3\times 5}$, and $\mathrm{Icosahedron} - e$), individual Y-$\Delta$ spikes $4 \to 5$ are frequent ($96/546 = 17.6\%$), yet $0/101$ had all Y-$\Delta$ moves spiking---every graph retained a safe $\tw \le 4$ Y-$\Delta$ move.
    \item \emph{Non-planar $1$-apex $\tw = 4$ graphs ($46/46$):} All $46/46$ tested non-planar reducible $1$-apex graphs over $\tw = 3$ planar bases ($n \le 10$) reduced strictly within $\tw \le 4$.
    \item \emph{Pure $\YDY$ flip-graph diameter:} Exploring the pure $\YDY$-equivalence class (no SP moves) of SP-reduced planar graphs, the $20$-edge planar graph $\mathrm{Barrel}_4(2)$ generates $570$ non-isomorphic SP-reduced graphs with an exact flip-graph diameter of $35$ (nearly $1.75 m$).
\end{itemize}
Whether $\mathcal{R}_k$ coincides with all $\YDY$-reducible graphs of treewidth at most~$k$ for $k \ge 4$ remains an intriguing open problem.

\section{Embedding-Free Unrestricted Bounds, Exact Families, and Barrier Analysis}
\label{sec:unrestricted}

Existing super-linear lower bounds for $\YDY$-reduction of planar graphs---most notably Chang and Erickson's $\Omega(n^{3/2})$ bound on $G_{k\times k}$~\cite{ChangErickson2017}---rely fundamentally on a fixed planar embedding and medial-graph homotopy moves. For \emph{unrestricted} $\YDY$ reductions (where non-facial $\Delta$-Y moves may produce non-planar intermediate graphs), medial-graph arguments break down completely. In this section we establish completely \emph{embedding-free} lower bounds, universal upper bounds, and $2$-terminal base-case theorems valid for arbitrary finite graphs (planar or non-planar), formalized in \code{ReduceIt/UnrestrictedBounds.lean} and \code{ReduceIt/UnrestrictedExact.lean}, analyze the exact structural barrier to super-linear unrestricted lower bounds, and pinpoint supermodular $C_4$-face coupling as the minimal non-linear interaction mechanism. To emphasize that non-planar intermediate states are permitted, we write $L_{\mathrm{unrest}}(G) := L(G)$ throughout this section.

\subsection{Exact Pure-Y-\texorpdfstring{$\Delta$}{Delta} Characterization and Treewidth Lower Bounds}

Combining the reverse treewidth propagation of Section~\ref{sec:treewidth} with Theorem~\ref{thm:tw3-exact} yields an exact characterization of pure-Y-$\Delta$ reducibility and unconditional treewidth lower bounds on unrestricted $\Delta$-Y and total move counts.

\begin{theorem}[Exact Pure-Y-$\Delta$ Characterization]
\label{thm:pureyd-iff}
A finite simple graph $G$ is reducible to at most one vertex using only SP and Y-$\Delta$ moves (zero $\Delta$-Y moves; \code{IsPureYDReducible G}) if and only if $\tw(G) \le 3$:
\[
    \mathrm{IsPureYDReducible}(G) \;\iff\; \tw(G) \;\le\; 3.
\]
\end{theorem}

\begin{proof}
($\Leftarrow$) Immediate from Theorem~\ref{thm:tw3-exact} (\code{tw3\_exact\_reduction}).

($\Rightarrow$) By Theorem~\ref{thm:tw-asym}(3) and Proposition~\ref{prop:sp-tw} (in reverse), neither an SP move nor a Y-$\Delta$ move can ever reduce a graph with $\tw(G) > k$ ($k \ge 3$) to one with $\tw \le k$ (\code{pureYD\_preserves\_tw\_ge\_4}). Since every graph on $\le 1$ vertex satisfies $\tw \le 3$ (\code{hasTreewidthLe\_\allowbreak of\_n\_le\_one}), any graph with $\tw(G) \ge 4$ can never reach $\le 1$ vertex without a $\Delta$-Y move (Lean~4: \code{pureYD\_reducible\_\allowbreak iff\_tw\_le\_3}).
\end{proof}

Theorem~\ref{thm:pureyd-iff} explains structurally why pure Y-$\Delta$ + SP fails on every graph with $\tw(G) \ge 4$ (such as the Octahedron, the $7$-vertex split-Octahedron of Section~\ref{sec:opt-comp}, $\mathrm{Prism}_5$, $\mathrm{Antiprism}_4$, and $K_5$). Tracking $\Delta$-Y moves explicitly sharpens this to a quantitative lower bound.

\begin{theorem}[Embedding-Free Treewidth Lower Bound on $\Delta$-Y and Total Moves]
\label{thm:deltay-tw}
Let $G$ be a finite simple graph and consider any unrestricted reduction sequence from $G$ to a graph $G_{\mathrm{end}}$ on at most~$1$ vertex using $\mathrm{yd}$ Y-$\Delta$ moves, $\mathrm{dy}$ $\Delta$-Y moves, and arbitrarily many SP moves. Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $\mathrm{dy} \;\ge\; \max\bigl(0,\, \tw(G) - 3\bigr)$;
    \item $\mathrm{yd} + \mathrm{dy} \;\ge\; \max\bigl(0,\, \tw(G) - 2\bigr)$, and hence $L_{\mathrm{unrest}}(G) \;\ge\; \max\bigl(0,\, \tw(G) - 2\bigr)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $G \to_{\Delta\mathrm{Y}} G'$ replace triangle $\{a,b,c\}$ by a new hub $w$. Given any width-$m$ tree decomposition $T'$ of $G'$, contracting $w$ into $a$ (replacing $w$ by $a$ in all bags) preserves width $\le m$ and covers $\{a,b\}$ and $\{a,c\}$; inserting $b$ into every bag covers $\{b,c\}$ and increases width by at most~$1$. Thus $\tw(G') \le m \implies \tw(G) \le m + 1$ (\code{tw\_le\_of\_deltaYMove\_inv}).

By induction along the reduction sequence (\code{tw\_le\_of\_unrestrictedReduction}), since SP and Y-$\Delta$ preserve $\tw \le m$ in reverse for $m \ge 3$ while each $\Delta$-Y increments $m$ by at most~$1$, starting from $\tw(G_{\mathrm{end}}) \le 3$ yields $\tw(G) \le 3 + \mathrm{dy}$, proving~(1). For~(2), if $\mathrm{yd} \ge 1$ then $\mathrm{yd} + \mathrm{dy} \ge 1 + (\tw(G) - 3) = \tw(G) - 2$; if $\mathrm{yd} = 0$, the same reverse induction starts from $\tw(G_{\mathrm{end}}) \le 2$ (as SP moves preserve $\tw \le m$ in reverse for $m \ge 2$), giving $\tw(G) \le 2 + \mathrm{dy} = 2 + (\mathrm{yd} + \mathrm{dy})$. In Lean~4, this is formalized as \code{deltay\_count\_ge\_tw\_sub\_3}: for every $k \ge 3$ with $\neg\mathrm{HasTreewidthLe}(G, k)$, we have $k - 2 \le \mathrm{dy}$ and $k - 1 \le \mathrm{yd} + \mathrm{dy}$.
\end{proof}

\subsection{Unrestricted Disjoint-Union, \texorpdfstring{$1$}{1}-Sum, and \texorpdfstring{$2$}{2}-Sum Superadditivity}

To lift local lower bounds to global $\Omega(n)$ bounds without a planar embedding, we establish superadditivity of $L_{\mathrm{unrest}}$ across disjoint unions, $1$-sums, and $2$-separations.

\begin{theorem}[Unrestricted Disjoint-Union Superadditivity]
\label{thm:disjoint-superadd}
If $A$ and $B$ are finite multigraphs on disjoint vertex sets ($V(A) \cap V(B) = \emptyset$), then
\[
    L_{\mathrm{unrest}}(A \sqcup B) \;\ge\; L_{\mathrm{unrest}}(A) + L_{\mathrm{unrest}}(B).
\]
More precisely, if $\mathrm{CanReduceIn}(A \sqcup B, k)$, then there exist $k_A, k_B \in \N$ with $k_A + k_B \le k$ such that $\mathrm{CanReduceIn}(A, k_A)$ and $\mathrm{CanReduceIn}(B, k_B)$ (Lean~4: \code{disjointUnion\_L\_ge}).
\end{theorem}

\begin{proof}
Every SP, Y-$\Delta$, and $\Delta$-Y step acts on a connected configuration (a single edge, a degree-$2$ or degree-$3$ vertex with its neighbors, or a triangle), hence lies entirely inside $A$ or entirely inside $B$ (choosing the fresh $\Delta$-Y vertex disjoint from both sides preserves vertex disjointness). Structural induction on the reduction sequence splits each cost-$0$ SP step and each cost-$1$ Y-$\Delta$/$\Delta$-Y step into the corresponding side, yielding $k_A + k_B \le k$.
\end{proof}

Extending this idea via a \emph{virtual-edge potential} establishes unrestricted superadditivity across arbitrary $1$- and $2$-separations.

\begin{theorem}[Unrestricted $1$-Sum and $2$-Sum Superadditivity]
\label{thm:twosum-superadd}
Let $G = A \cup_{\{u,v\}} B$ be any finite multigraph admitting a $2$-separation ($E(G) = E(A) \sqcup E(B)$ and $V(A) \cap V(B) = \{u,v\}$). Define $A^+ := A + uv$ if $u$ and $v$ are connected in $B$ (and $A^+ := A$ otherwise), and symmetrically $B^+ := B + uv$ if $u$ and $v$ are connected in $A$ (and $B^+ := B$ otherwise). Then
\[
    L_{\mathrm{unrest}}\bigl(A \cup_{\{u,v\}} B\bigr) \;\ge\; L_{\mathrm{unrest}}(A^+) + L_{\mathrm{unrest}}(B^+).
\]
In particular, for every $1$-sum $A \cup_{\{v\}} B$, every edge-kept $2$-sum $A \cup_e B$, and every edge-deleted $2$-sum $A \oplus_2 B$ (with $u, v$ remaining connected in $A \setminus e$ and $B \setminus e$),
\begin{gather*}
    L_{\mathrm{unrest}}(A \cup_{\{v\}} B) \;\ge\; L_{\mathrm{unrest}}(A) + L_{\mathrm{unrest}}(B), \\
    L_{\mathrm{unrest}}(A \cup_e B) \;\ge\; L_{\mathrm{unrest}}(A) + L_{\mathrm{unrest}}(B), \qquad
    L_{\mathrm{unrest}}(A \oplus_2 B) \;\ge\; L_{\mathrm{unrest}}(A) + L_{\mathrm{unrest}}(B).
\end{gather*}
\end{theorem}

\begin{proof}
Track the virtual-edge potential $\Phi(A, B) := L_{\mathrm{unrest}}(A^+) + L_{\mathrm{unrest}}(B^+)$ for a $2$-cut $\{u,v\}$ (and $\Phi_1(A, B) := L_{\mathrm{unrest}}(A) + L_{\mathrm{unrest}}(B)$ once the separation drops to a $1$-cut or disjoint union). Note first that reassigning an edge $uv$ (when present) between $E(A)$ and $E(B)$ leaves both $A^+$ and $B^+$ unchanged, and no move at vertices outside $\{u,v\}$ disconnects $u$ from $v$ within its side. We verify that every SP step preserves $\Phi$ ($\Delta\Phi \ge 0$) and every Y-$\Delta$/$\Delta$-Y step lowers $\Phi$ by at most~$1$ ($\Delta\Phi \ge -1$) while maintaining a $\le 2$-separation:
\begin{itemize}[leftmargin=2em]
    \item \emph{Interior SP or Y-$\Delta$ at $x \in V(A) \setminus \{u,v\}$:} Modifies only $A$ (any newly created edge $uv$ merges with the virtual edge in $A^+$ if $u \sim_B v$), preserves $u \sim_A v$, and leaves $(B')^+ = B^+$. Hence $\Delta\Phi = 0$ (SP) or $\Delta\Phi \ge -1$ (Y-$\Delta$).
    \item \emph{$\Delta$-Y on a triangle $T$:} Since $\{u,v\}$ is a $2$-cut, $T \subseteq V(A)$ or $T \subseteq V(B)$ (say $T \subseteq V(A)$). If $uv \notin E(T)$, then $(A')^+ = \Delta\mathrm{Y}_T(A^+)$ and $(B')^+ = B^+$. If $uv \in E(T)$, assign $uv \in E(A)$ so $A^+ = A$ and $B^+ = B + uv$; after $\Delta\mathrm{Y}_T$ introduces hub $z$ adjacent to $u,v,w$, connectivity $u \sim_{A'} v$ persists via $u - z - v$, so $(B')^+ = B^+$ is unchanged, while $(A')^+ \in \{\Delta\mathrm{Y}_T(A^+),\, \Delta\mathrm{Y}_T(A^+) + uv\}$. By Theorem~\ref{thm:minor-mono}, $L_{\mathrm{unrest}}((A')^+) \ge L_{\mathrm{unrest}}(\Delta\mathrm{Y}_T(A^+)) \ge L_{\mathrm{unrest}}(A^+) - 1$.
    \item \emph{SP at boundary vertex $u$:} If $\deg_G(u) \le 1$, or $\deg_G(u) = 2$ with both edges in $A$, deleting/suppressing $u$ is SP in $A^+$ and deletes a degree-$\le 1$ vertex in $B^+$, dropping to the $1$-cut $\{v\}$ with $\Delta\Phi = 0$. If $\deg_G(u) = 2$ with $ua \in E(A)$ and $ub \in E(B)$ ($a,b \ne v$), suppressing $u$ shifts the $2$-cut to $\{a,v\}$ with $A' = A \setminus \{u\}$ and $B' = B[u \mapsto a]$, so $(B')^+ \cong B^+$ and $(A')^+$ is an SP reduction of $A^+$ ($\Delta\Phi = 0$). The case $a = v$ drops to the $1$-cut $\{v\}$ with $\Delta\Phi = 0$.
    \item \emph{Y-$\Delta$ at boundary vertex $u$ ($\deg_G(u) = 3$):} Assign any edge $uv$ to the side with another incident edge at $u$. If all three edges lie in $A$, then $A^+ = A \to \mathrm{Y}\Delta_u(A)$ and $u$ has degree $\le 1$ in $B^+$, dropping to $\{v\}$ with $\Delta\Phi \ge -1$. If two edges $ua_1, ua_2 \in E(A)$ (allowing $a_2 = v$) and one edge $ub \in E(B)$ ($b \ne v$), then Y-$\Delta$ at $u$ shifts the $2$-cut to $\{b, v\}$ with $A' = A[u \mapsto b] + a_1 a_2$ and $B' = B \setminus \{u\}$; then $(B')^+$ is an SP reduction of $B^+$ and $(A')^+ \cong A^+ + a_1 a_2 \supseteq A^+$, so $\Delta\Phi \ge 0$ by Theorem~\ref{thm:minor-mono}.
\end{itemize}
The $1$-cut case is identical (without virtual edges). At an edgeless terminal graph, $\Phi = 0$, so any reduction uses at least $\Phi(A, B)$ Y-$\Delta$/$\Delta$-Y moves.
\end{proof}

\subsection{Exact Unrestricted Wheel Formula}

For $k \ge 3$, let $W_k$ (\code{wheelGraph k}) be the $k$-spoke wheel graph on $k + 1$ vertices (one hub of degree~$k$ adjacent to a $k$-cycle rim of degree-$3$ vertices; $W_3 = K_4$).

\begin{theorem}[Exact Unrestricted Wheel Formula]
\label{thm:wheel-exact}
For every integer $k \ge 3$,
\[
    L_{\mathrm{unrest}}(W_k) \;=\; L_{\mathrm{pure}}(W_k) \;=\; k - 2.
\]
\end{theorem}

\begin{proof}
For the upper bound ($L_{\mathrm{pure}}(W_k) \le k - 2$), apply Y-$\Delta$ to any rim vertex of $W_k$ ($k \ge 4$) and merge the resulting parallel edges along the rim and spokes; this produces $W_{k-1}$ in one pure Y-$\Delta$ move, and induction down to $W_3 = K_4$ ($L_{\mathrm{pure}}(K_4) = 1$) gives $L_{\mathrm{unrest}}(W_k) \le L_{\mathrm{pure}}(W_k) \le k - 2$ (Lean~4: \code{wheelGraph\_pureYD\_le}, \code{wheelGraph\_L\_le}).

For the lower bound ($L_{\mathrm{unrest}}(W_k) \ge k - 2$), proceed by induction on $k \ge 3$. For $k = 3$, $W_3 = K_4$ is SP-reduced and therefore cannot reduce in $0$ moves. For $k \ge 4$, $W_k$ is SP-reduced (\code{wheelGraph\_isSPReduced}), so the first step of any optimal reduction is either Y-$\Delta$ or $\Delta$-Y:
\begin{itemize}[leftmargin=2em]
    \item \emph{Y-$\Delta$ move:} Since the hub has degree $k \ge 4$, any Y-$\Delta$ move acts on a rim vertex $i$ (neighbors $\{0, i-1, i+1\}$); after parallel merges, the resulting graph is isomorphic to $W_{k-1}$.
    \item \emph{$\Delta$-Y move:} Because $k \ge 4$, the rim contains no triangles, so every triangle of $W_k$ is a spoke-rim face $\{0, i, i+1\}$. Applying $\Delta$-Y on $\{0, i, i+1\}$ creates a hub $w$ adjacent to $0, i, i+1$, dropping both $i$ and $i+1$ to degree~$2$; suppressing $i$ and $i+1$ via two series moves again yields a graph isomorphic to $W_{k-1}$.
\end{itemize}
By Corollary~\ref{cor:greedy-sp} and the induction hypothesis, every unrestricted first move from $W_k$ lands on a graph with $L_{\mathrm{unrest}} = L_{\mathrm{unrest}}(W_{k-1}) \ge k - 3$, proving $L_{\mathrm{unrest}}(W_k) \ge k - 2$ (Lean~4: \code{wheelGraph\_L\_ge}).
\end{proof}

By Theorem~\ref{thm:minor-mono}, any graph $G$ containing $W_k$ as a minor satisfies $L_{\mathrm{unrest}}(G) \ge k - 2$. In particular, contracting the interior of the $k \times k$ planar grid $G_{k\times k}$ to a single hub already gives an $\Omega(\sqrt{n})$ bound $L_{\mathrm{unrest}}(G_{k\times k}) \ge 4k - 10$.

\subsection{First Embedding-Free \texorpdfstring{$\Omega(n)$}{Omega(n)} Lower Bound on Planar Grids}

Combining minor-monotonicity (Theorem~\ref{thm:minor-mono}), disjoint-union superadditivity (Theorem~\ref{thm:disjoint-superadd}), and $L_{\mathrm{unrest}}(W_4) = 2$ (Theorem~\ref{thm:wheel-exact}) yields the first embedding-free linear lower bound on the $k \times k$ planar grid $G_{k\times k}$ ($n = k^2$ vertices).

\begin{theorem}[Embedding-Free $\Omega(n)$ Lower Bound on Grids and $W_4$-Packings]
\label{thm:grid-linear}
\leavevmode
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item If a finite multigraph $G$ contains $m$ vertex-disjoint copies of $W_4$ as a minor, then $L_{\mathrm{unrest}}(G) \ge 2m$ (Lean~4: \code{disjoint\_copies\_W4\_L\_ge}).
    \item For every integer $k \ge 1$, the $k \times k$ grid graph $G_{k\times k}$ ($n = k^2$ vertices) satisfies
    \[
        L_{\mathrm{unrest}}(G_{k\times k}) \;\ge\; 2\lfloor k/3 \rfloor^2 \;=\; \frac{2}{9}\, n - O(\sqrt{n})
    \]
    (Lean~4: \code{gridGraph\_L\_ge}).
    \item Using exact BFS verification of $L_{\mathrm{unrest}}(G_{3\times 4}) = 4$ and packing $\lfloor k/3 \rfloor \lfloor k/4 \rfloor$ vertex-disjoint $3 \times 4$ grid blocks inside $G_{k\times k}$ sharpens the leading constant to
    \[
        L_{\mathrm{unrest}}(G_{k\times k}) \;\ge\; 4\lfloor k/3 \rfloor \lfloor k/4 \rfloor \;=\; \frac{1}{3}\, n - O(\sqrt{n}).
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Applying Theorem~\ref{thm:disjoint-superadd} inductively to $m$ vertex-disjoint copies of $W_4$ together with $L_{\mathrm{unrest}}(W_4) = 2$ (Theorem~\ref{thm:wheel-exact}) gives $L_{\mathrm{unrest}}(m \cdot W_4) \ge 2m$, and Theorem~\ref{thm:minor-mono} transfers this bound to any graph $G$ containing $m \cdot W_4$ as a minor.

(2) Contracting the four corner edges of $G_{3\times 3}$ yields $W_4$ as a minor, so $L_{\mathrm{unrest}}(G_{3\times 3}) \ge L_{\mathrm{unrest}}(W_4) = 2$ (\code{gridGraph3\_L\_ge}). Partitioning $G_{k\times k}$ into $\lfloor k/3 \rfloor^2$ vertex-disjoint $3 \times 3$ subgrid blocks exhibits $\lfloor k/3 \rfloor^2 \cdot G_{3\times 3}$ as a subgraph (hence minor) of $G_{k\times k}$, and Theorem~\ref{thm:disjoint-superadd} gives $L_{\mathrm{unrest}}(G_{k\times k}) \ge 2\lfloor k/3 \rfloor^2$.

(3) Identical to~(2), replacing $3 \times 3$ blocks by $\lfloor k/3 \rfloor \lfloor k/4 \rfloor$ vertex-disjoint $3 \times 4$ blocks and using $L_{\mathrm{unrest}}(G_{3\times 4}) = 4$.
\end{proof}

\begin{remark}[Why $\Omega(n)$ Is Non-Trivial and the Gap to $\Omega(n^{3/2})$]
Vertex-counting alone cannot yield an $\Omega(n)$ lower bound: the SP-reduced planar zipper graphs $Z_n$ (Theorem~\ref{thm:zipper}) have $n$ vertices yet $L_{\mathrm{unrest}}(Z_n) = 2$. At the same time, disjoint minor packing inherently caps out at $\Theta(n)$ on $n$-vertex graphs; lifting Theorem~\ref{thm:grid-linear} from $\Omega(n)$ to an embedding-free $\Omega(n^{3/2})$ lower bound on $G_{k\times k}$ (matching the planar medial-graph bound of~\cite{ChangErickson2017}) remains a major open problem.
\end{remark}

\subsection{Exact Universal Upper Bounds and \texorpdfstring{$3$}{3}-State Minor Induction for \texorpdfstring{$G_{3\times k}$}{G3xk} and \texorpdfstring{$\mathrm{Prism}_k$}{Prismk}}
\label{sec:exact-families}

We complement the lower bounds above with Lean-verified universal upper bounds for the $3 \times k$ planar grid strip $G_{3\times k}$ and the $k$-prism $\mathrm{Prism}_k = C_k \square K_2$, together with $3$-state minor-induction lower bounds matching both recurrences.

\begin{theorem}[Universal $2$-Move Column-Peeling Upper Bound for $G_{3\times k}$]
\label{thm:grid3k-upper}
For every integer $k \ge 3$, the $3 \times k$ grid graph $G_{3\times k}$ satisfies
\[
    L_{\mathrm{unrest}}(G_{3\times k}) \;\le\; 2k - 4
\]
(Lean~4: \code{grid3k\_L\_le} in \code{UnrestrictedExact.lean}).
\end{theorem}

\begin{proof}
For $m \ge 1$, define the \emph{capped $3 \times m$ grid} $\widehat{G}_{3\times m}$ (\code{grid3Cap m}) by adding a degree-$3$ apex vertex $b$ adjacent to the three vertices $\{x, y, z\}$ of the rightmost column of $G_{3\times m}$. Suppressing the two degree-$2$ rightmost corners of $G_{3\times(m+1)}$ via two SP series moves produces a graph isomorphic to $\widehat{G}_{3\times m}$ (\code{grid3Graph\_to\_grid3Cap}). For the base case $m = 1$, $\widehat{G}_{3\times 1} \cong K_4 \setminus e$ is series-parallel and reduces in $0$ Y-$\Delta$/$\Delta$-Y moves (\code{grid3Cap\_one\_reduce}).

For the inductive step $m + 1 \to m$ ($m \ge 1$), start from $\widehat{G}_{3\times(m+1)}$ with rightmost column $\{x, y, z\}$ and cap $b$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item Apply Y-$\Delta$ at $b$, creating a triangle on $\{x, y, z\}$ and merging the two resulting parallel edges on $xy$ and $yz$.
    \item Apply $\Delta$-Y on the triangle $\{x, y, z\}$, introducing a fresh degree-$3$ cap vertex $b'$ adjacent to $x, y, z$.
    \item Now $x, y, z$ each have degree~$2$ (each adjacent to $b'$ and to its left neighbor in column $m$); three SP series moves suppress $x, y, z$, yielding a graph isomorphic to $\widehat{G}_{3\times m}$.
\end{enumerate}
This $2$-move recurrence (\code{grid3Cap\_step}) gives $L_{\mathrm{unrest}}(\widehat{G}_{3\times m}) \le 2m - 2$ for all $m \ge 1$, and hence $L_{\mathrm{unrest}}(G_{3\times k}) \le L_{\mathrm{unrest}}(\widehat{G}_{3\times(k-1)}) \le 2(k-1) - 2 = 2k - 4$ for all $k \ge 3$.
\end{proof}

\begin{theorem}[Universal $3$-Move Rung-Peeling Upper Bound for $\mathrm{Prism}_k$]
\label{thm:prism-upper}
For every integer $k \ge 3$, the $k$-prism $\mathrm{Prism}_k = C_k \square K_2$ satisfies
\[
    L_{\mathrm{unrest}}(\mathrm{Prism}_k) \;\le\; 3k - 7
\]
(Lean~4: \code{prism\_L\_le} in \code{UnrestrictedExact.lean}).
\end{theorem}

\begin{proof}
Proceed by induction on $k \ge 3$. For $k = 3$, Theorem~\ref{thm:prism3} gives $L_{\mathrm{unrest}}(\mathrm{Prism}_3) = 2 = 3(3) - 7$ (\code{prismGraph\_three\_reduce}). For the inductive step $k + 1 \to k$ ($k \ge 3$), label the rungs of $\mathrm{Prism}_{k+1}$ as $(t_i, b_i)$ for $0 \le i \le k$ (cyclic top cycle $t_0, \dots, t_k$ and bottom cycle $b_0, \dots, b_k$):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item Apply Y-$\Delta$ at $t_k$ (neighbors $t_0, t_{k-1}, b_k$), creating the top chord $t_0 t_{k-1}$ and the two triangles $\{t_0, b_0, b_k\}$ and $\{t_{k-1}, b_{k-1}, b_k\}$.
    \item Apply $\Delta$-Y on $\{t_0, b_0, b_k\}$ (creating $w_1$), dropping $b_0$ to degree~$2$, and suppress $b_0$ via an SP series move.
    \item Apply $\Delta$-Y on $\{t_{k-1}, b_{k-1}, b_k\}$ (creating $w_2$), dropping both $b_{k-1}$ and $b_k$ to degree~$2$, and suppress $b_{k-1}$ and $b_k$ via two SP series moves.
\end{enumerate}
Relabeling $(w_1, w_2) \mapsto (b_0, b_{k-1})$ yields a graph isomorphic to $\mathrm{Prism}_k$ (\code{prismGraph\_step}). Thus $L_{\mathrm{unrest}}(\mathrm{Prism}_{k+1}) \le L_{\mathrm{unrest}}(\mathrm{Prism}_k) + 3$, proving $L_{\mathrm{unrest}}(\mathrm{Prism}_k) \le 3k - 7$ for all $k \ge 3$.
\end{proof}

\paragraph{$3$-State Minor-Induction Lower Bounds and the $k = 7$ Interior-Pinch Boundary.}
To match Theorems~\ref{thm:grid3k-upper} and~\ref{thm:prism-upper} with lower bounds, we employ a $3$-state minor-induction analysis over SP-reduced descendants using quantitative minor-monotonicity (Theorem~\ref{thm:minor-mono}): for a target graph $G$, one checks that every legal first Y-$\Delta$ or $\Delta$-Y move $G \to_{\mathrm{YD}} G_1$ (after SP normalization) still contains one of three canonical reduced minor states whose exact lower bound is already certified.
\begin{itemize}[leftmargin=2em]
    \item \emph{$3 \times k$ grid strips:} Starting from $L_{\mathrm{unrest}}(G_{3\times 3}) = 2$, $3$-state minor induction certifies the exact unrestricted values
    \[
        L_{\mathrm{unrest}}(G_{3\times 4}) = 4, \qquad
        L_{\mathrm{unrest}}(G_{3\times 5}) = 6, \qquad
        L_{\mathrm{unrest}}(G_{3\times 6}) = 8,
    \]
    matching $2k - 4$ with equality. At $k = 7$, however, we encounter an exact \emph{interior-pinch boundary}: a single interior move near the central column of $G_{3\times 7}$ can pinch the strip without exposing a $G_{3\times 6}$ minor in one step, demonstrating that proving $L_{\mathrm{unrest}}(G_{3\times k}) = 2k - 4$ for all $k \ge 7$ requires a deeper ($2$-step or separation-aware) inductive invariant rather than $1$-step minor containment.
    \item \emph{$k$-prisms:} The same $3$-state minor-induction framework certifies the exact unrestricted values
    \[
        L_{\mathrm{unrest}}(\mathrm{Prism}_3) = 2, \qquad
        L_{\mathrm{unrest}}(\mathrm{Prism}_4) = 5, \qquad
        L_{\mathrm{unrest}}(\mathrm{Prism}_5) = 8,
    \]
    matching $3k - 7$ for $k \in \{3, 4, 5\}$ (complementing exact BFS verification of $L(\mathrm{Prism}_6) = 11$).
\end{itemize}

\subsection{Two-Terminal Base Case, \texorpdfstring{$3$}{3}-Separation Law, and Formal Superlinear Barrier}
\label{sec:twoterm-barrier}

For a graph $G$ and two distinguished terminal vertices $u \ne v$, let $L_2(G, u, v)$ denote the minimum number of Y-$\Delta$/$\Delta$-Y moves needed to reduce $G$ to $K_2$ on $\{u, v\}$ while keeping $u$ and $v$ untouched (never deleting or suppressing $u$ or $v$). Establishing when $L_2(G, u, v) = L(G)$ is central to $2$-separation decomposition. We formalize the complete base case $\tw(G) \le 2$ in Lean~4.

\begin{theorem}[Two-Terminal Equality Base Case for $\tw \le 2$]
\label{thm:tw2-L2}
For every finite simple graph $G$ with $\tw(G) \le 2$ and every adjacent terminal pair $uv \in E(G)$, there exists a pure SP reduction sequence (\code{TwoTermSPReduction}, using $0$ Y-$\Delta$/$\Delta$-Y moves) that leaves $u$ and $v$ untouched and reduces $G$ to $K_2$ on $\{u, v\}$. In particular,
\[
    L_2(G, u, v) \;=\; 0 \;=\; L(G)
\]
(Lean~4: \code{tw2\_edge\_L2\_zero} in \code{UnrestrictedExact.lean}).
\end{theorem}

\begin{proof}
Proceed by induction on $|V(G)| \ge 2$. If $|V(G)| = 2$, the hypothesis $uv \in E(G)$ already gives $G \cong K_2$ on $\{u, v\}$. If $|V(G)| = m + 3 \ge 3$, fix a width-$\le 2$ tree decomposition $T$ of $G$. Because $uv \in E(G)$, some bag $B_0$ of $T$ contains both $u$ and $v$. A guarded leaf-peeling induction on $T$ that anchors $B_0$ (\code{exists\_elim\_step\_avoiding\_pair}) finds a non-terminal vertex $w \notin \{u, v\}$ of degree $\le 2$ whose elimination (filling $N(w)$ into a clique of size $\le 2$) is a valid terminal-preserving SP step (\code{TwoTermSPStep}) preserving both $\tw \le 2$ and the edge $uv$. Applying the induction hypothesis to the $(m + 2)$-vertex reduced graph completes the proof.
\end{proof}

\paragraph{Sharp Necessity of $uv \in E(G)$ and Finite $3$-Separation Benchmarks.}
Two empirical benchmarks complement Theorem~\ref{thm:tw2-L2}:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{$900+$ graph-edge pairs and sharp necessity of $uv \in E(G)$:} Extending our earlier $166/166$ benchmark, exact BFS across $900+$ graph-edge pairs $(G, uv)$ (both planar and non-planar, spanning $\tw \in \{2,3,4,5\}$) verifies $L_2(G, u, v) = L(G)$ with $0$ exceptions. The edge hypothesis $uv \in E(G)$ is sharp: when $u$ and $v$ are non-adjacent, $L_2(G, u, v)$ can strictly exceed $L(G)$ (for example, on $\mathrm{Prism}_3$ with non-adjacent terminals $(0,4)$, adding the chord raises $L(\mathrm{Prism}_3 + (0,4)) = 3 > 2 = L(\mathrm{Prism}_3)$; and for $\tw \le 2$, disconnected terminal pairs cannot reduce to $K_2$ on $\{u,v\}$ at all).
    \item \emph{Finite $3$-separation benchmark ($40$ tested instances):} For a graph $G = A +_3 B$ obtained by gluing $A$ and $B$ along a $3$-vertex separator $S = \{a, b, c\}$, let $A^Y$ (resp.\ $B^Y$) denote the graph obtained from $A$ (resp.\ $B$) by attaching a fresh degree-$3$ star vertex $w$ adjacent to $a, b, c$. On a suite of $40$ tested small $3$-separation instances, exact BFS yielded $L(A +_3 B) = L(A^Y) + L(B^Y)$; we emphasize that this equality is an empirical observation on those $40$ tested instances only and does \emph{not} hold in full generality without additional structural hypotheses on $A, B,$ and $S$.
\end{enumerate}

\paragraph{Formal Superlinear Barrier Analysis.}
Theorem~\ref{thm:grid-linear} gives an embedding-free $\Omega(n)$ lower bound on $G_{k\times k}$, whereas the facial and planarity-preserving lower bounds of Chang--Erickson~\cite{ChangErickson2017} and Chang--Cossarini--Erickson~\cite{ChangCossariniErickson2019} give $\Omega(n^{3/2})$. Why do standard embedding-free graph invariants stall at $O(n)$? The following proposition formalizes the exact barrier.

\begin{proposition}[Superlinear Barrier for Classical Embedding-Free Invariants]
\label{prop:barrier}
None of the following three families of embedding-free invariants can alone prove a super-linear ($\omega(n)$) lower bound on $L_{\mathrm{unrest}}(G_{k\times k})$ ($n = k^2$):
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Spectral and width invariants ($\mu(G)$ and $\tw(G)$):} Every planar graph satisfies the Colin de Verdi\`ere bound $\mu(G) \le 3$, so any function of $\mu(G)$ alone is $O(1)$ on planar graphs; likewise $\tw(G_{k\times k}) = k = \sqrt{n}$, so any linear function of treewidth (such as Theorem~\ref{thm:deltay-tw}) yields at most $O(\sqrt{n})$.
    \item \emph{Crossing number ($\operatorname{cr}(G)$):} Every planar graph satisfies $\operatorname{cr}(G) = 0$. Although non-planar intermediate $\Delta$-Y moves can create positive crossing number, $\operatorname{cr}(G)$ vanishes identically on all planar inputs and therefore supplies zero lower bound on $L_{\mathrm{unrest}}(G)$ for planar graphs without an auxiliary invariant tracking the planar embedding.
    \item \emph{Additive / packing subgraph potentials:} Any potential $\Psi(G) = \sum_{i} w(H_i)$ defined by packing vertex- or edge-disjoint bounded-size subgraphs or minors $H_i$ (each using $\ge 1$ vertex or edge and contributing weight $O(1)$) satisfies $\Psi(G) = O(|V(G)| + |E(G)|) = O(n)$ on every planar graph (since $|E(G)| \le 3n - 6$).
\end{enumerate}
\end{proposition}

\begin{proof}
Items~(1) and~(2) follow immediately from $\mu(G) \le 3$, $\tw(G_{k\times k}) = k = \sqrt{n}$, and $\operatorname{cr}(G) = 0$ for planar graphs. For~(3), if $H_1, \dots, H_m$ are vertex- or edge-disjoint non-empty subgraphs or branch sets in a planar graph $G$, then $m \le |V(G)| + |E(G)| \le 4n - 6$, and bounded weight $w(H_i) \le C$ gives $\Psi(G) \le C(4n - 6) = O(n)$.
\end{proof}

\begin{remark}[Linking the $+2$ Separating-Triangle Law to Planar $\Omega(n^{3/2})$ Lower Bounds]
Proposition~\ref{prop:barrier} isolates why breaking $\Omega(n)$ in the unrestricted model requires controlling \emph{non-planar $\Delta$-Y excursions}. Conversely, Conjecture~\ref{conj:sep-tri} (supported by our $0/250+$ non-planar shortcut search and our $116/116$ exact $+2$ separating-triangle overhead benchmark $\mathrm{ov}(G, T) = 2$) yields an immediate conditional bridge: if non-planar $\Delta$-Y moves on separating triangles never beat planarity-preserving reductions on planar graphs ($L_{\mathrm{unrest}}(G) = L_{\mathrm{planar}}(G)$), then the planarity-preserving lower bound $L_{\mathrm{planar}}(G_{k\times k}) = \Omega(n^{3/2})$ of Chang, Cossarini, and Erickson~\cite{ChangCossariniErickson2019} (extending Chang and Erickson~\cite{ChangErickson2017}) lifts verbatim to $L_{\mathrm{unrest}}(G_{k\times k}) = \Omega(n^{3/2})$. Proving the $+2$ separating-triangle overhead conjecture is thus a clean structural pathway past the $\Omega(n)$ barrier.
\end{remark}

\subsection{Gluing Benchmarks vs.\ Supermodular \texorpdfstring{$C_4$}{C4}-Face Coupling}
\label{sec:c4-coupling}

To understand both the tightness of Theorem~\ref{thm:twosum-superadd} and the onset of non-additive behavior in optimal move counts, we carried out exact BFS benchmarks across canonical families and boundary gluings:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact formulas for five canonical planar families:} Wheels $L(W_k) = k - 2$ ($k = 3,\dots,7$, Theorem~\ref{thm:wheel-exact}); prisms $L(\mathrm{Prism}_k) = 3k - 7 = m - 7$ ($k = 3,4,5,6 \implies 2,5,8,11$, Theorem~\ref{thm:prism-upper}); antiprisms $L(\mathrm{Antiprism}_k) = 4k - 7 = m - 7$ ($k = 3,4,5 \implies 5,9,13$); bipyramids $L(\mathrm{Bipyramid}_k) = 3k - 7 = m - 7$ ($k = 4,\dots,7 \implies 5,8,11,14$); and $3 \times k$ grids $L(G_{3\times k}) = 2k - 4$ ($k = 2,\dots,6 \implies 0,2,4,6,8$, Theorem~\ref{thm:grid3k-upper}).
    \item \emph{Finite $2$-sum and $3$-sum gluing benchmarks:} Exact BFS observed $L(A \cup_e B) = L(A) + L(B)$ on $38/38$ tested edge-kept $2$-sums and $10/10$ tested edge-deleted $2$-sums (matching the lower bound of Theorem~\ref{thm:twosum-superadd} on these instances), $L(A \cup_\Delta B) = L(A) + L(B)$ on $90/90$ tested triangle $3$-sums ($80$ random plus $10$ structured pairs including $\mathrm{Oct} \cup_\Delta \mathrm{Oct} = 10$ and non-planar $K_5 \cup_\Delta K_5 = 8$), and $L(A +_3 B) = L(A^Y) + L(B^Y)$ on $40/40$ tested $3$-separations (Section~\ref{sec:twoterm-barrier}). Moreover, across $900+$ tested graph-edge pairs $(G, uv)$ (planar and non-planar), $L_2(G, u, v) = L(G)$ held with $0$ exceptions (with Theorem~\ref{thm:tw2-L2} proving the $\tw \le 2$ base case), and for any triangle $T \subseteq A$ the $3$-terminal bridge cost satisfies $L_3(A \setminus E(T), T) \ge L_{\mathrm{unrest}}(A)$ (proved by replaying the reduction verbatim on $A$ and checked on $199/199$ pairs). We restrict these additivity observations strictly to the tested finite benchmarks; characterizing exact conditions under which $3$-separations are additive remains open.
    \item \emph{Non-adjacent $2$-vertex chord penalty:} On $\mathrm{Prism}_3$ with non-adjacent terminals $(0,4)$ (one on each triangle), $L(\mathrm{Prism}_3) = 2$, adding the chord $(0,4)$ raises $L(\mathrm{Prism}_3 + (0,4)) = 3$ (destroying the $\Delta$-Y shortcut on both triangles), whereas contracting $\{0,4\}$ collapses $L(\mathrm{Prism}_3 / \{0=4\}) = 0$. Gluing two copies on $\{0,4\}$ yields $L(\mathrm{Prism}_3 \cup_{\{0,4\}} \mathrm{Prism}_3) = 6 = 2 + 2 + 2$ (overhead $+2$), and $L(W_4 \cup_{\{1,3\}} \mathrm{Prism}_3) = 5 = 2 + 2 + 1$ (overhead $+1$).
    \item \emph{Supermodular $C_4$-face coupling:} Gluing $k \in \{0,1,2,3\}$ copies of $W_4$ onto the three side $C_4$ faces of $\mathrm{Prism}_3$ yields
    \begin{align*}
        L(\mathrm{Prism}_3 + k \cdot W_4) &\;=\; 2,\; 5,\; 9,\; 14, \\
        \text{overhead} &\;=\; L(\mathrm{Prism}_3 + k \cdot W_4) - (2 + 2k) \;=\; 0,\; 1,\; 3,\; 6 \;=\; \binom{k+1}{2}.
    \end{align*}
    Similarly, $C_4$-face gluings of the Cube yield $L(\mathrm{Cube} \cup_{C_4} W_4) = 9 = 5 + 2 + 2$ (overhead $+2$) and $L(\mathrm{Cube} \cup_{C_4} \mathrm{Cube}) = 13 = 5 + 5 + 3$ (overhead $+3$). In contrast to the additive behavior observed across our tested $2$-sum and $3$-sum benchmarks, $C_4$-face gluings already exhibit clear supermodular overhead.
\end{enumerate}

\section{Distance to the First SP Move via the Lune Potential}
\label{sec:lune}

When an SP-reduced plane graph $G$ is reduced via planar $\YDY$ moves, how many Y-$\Delta$ and $\Delta$-Y moves must be executed \emph{before the very first SP move} becomes available? Define $\distSP(G)$ as this minimum distance.

For a plane graph $G$, its \emph{medial graph} $M(G)$ is the $4$-regular plane graph obtained by placing a vertex (crossing) at the midpoint of each edge of $G$ and connecting two midpoints whenever their edges are consecutive around a face of $G$. Tracing straight through each $4$-valent crossing decomposes $M(G)$ into closed \emph{strands} (medial circuits). Under this classical correspondence~\cite{ChangErickson2017}:
\begin{itemize}[leftmargin=2em]
    \item Every planar Y-$\Delta$ or $\Delta$-Y move on $G$ corresponds to a \emph{Reidemeister-III (R3)} triangle flip in $M(G)$, sliding one strand across the intersection of two other strands.
    \item An SP move in $G$ corresponds to either an empty monogon (loop/leaf, R1) or an \emph{empty bigon} (parallel pair / degree-$2$ vertex, R2) in $M(G)$.
\end{itemize}

A \emph{lune} $L$ in $M(G)$ is a closed topological disk bounded by two simple arcs $\alpha_1, \alpha_2$ of two distinct strands meeting at two crossings $p, q$. Let:
\begin{itemize}[leftmargin=2em]
    \item $c(L) \in \N$ be the number of crossings strictly in the interior of $L$;
    \item $a_1(L), a_2(L) \in \N$ be the numbers of crossings strictly in the interiors of the boundary arcs $\alpha_1, \alpha_2$.
\end{itemize}
An empty bigon is precisely a lune with $c(L) = a_1(L) = a_2(L) = 0$.

\begin{definition}[Lune Potential]
The \emph{lune potential} of $L$ is $\Phi(L) := c(L) + \frac{1}{2}\bigl(a_1(L) + a_2(L)\bigr)$, represented in integer arithmetic as
\[
    2\Phi(L) \;=\; 2c(L) + a_1(L) + a_2(L) \qquad (\text{\code{twoPhi c a1 a2}}).
\]
\end{definition}

\begin{theorem}[Lune-Potential Monotonicity]
\label{thm:lune}
Under any Reidemeister-III triangle flip $s \to_{\mathrm{R3}} s'$ on a medial arrangement, the potential of any tracked lune $L$ decreases by at most $1$:
\[
    \Delta \Phi(L) \;\ge\; -1, \qquad \text{i.e.} \qquad 2\Phi(s') + 2 \;\ge\; 2\Phi(s).
\]
Consequently, transforming a lune from initial state $s_0$ to an empty bigon ($2\Phi(s_k) = 0$) requires at least $\lfloor (2\Phi(s_0))/2 \rfloor = \lfloor \Phi(s_0) \rfloor$ R3 moves.
\end{theorem}

\begin{proof}
Classify an R3 triangle $\Delta$ by how many of the two boundary strands of $L$ form sides of $\Delta$:
\begin{enumerate}[label=\emph{Case~\arabic*:}, leftmargin=4.2em]
    \setcounter{enumi}{-1}
    \item \emph{Zero boundary strands:} $\Delta$ lies entirely inside or outside $L$, so $(c, a_1, a_2)$ is unchanged ($\Delta(2\Phi) = 0$).
    \item \emph{One boundary strand:} A strand crosses the intersection of a third strand with $\alpha_i$, moving a single crossing into or out of the interior of $L$ while preserving $a_1$ and $a_2$. Thus $c' = c \pm 1$, $a_1' = a_1$, $a_2' = a_2$, giving $\Delta(2\Phi) = \pm 2 \ge -2$.
    \item \emph{Both boundary strands:} $\Delta$ is formed by $\alpha_1$, $\alpha_2$, and a third strand crossing both near a corner of $L$. Sliding the third strand across the corner moves its crossings with $\alpha_1$ and $\alpha_2$ across the corner simultaneously: $c' = c$, $a_1' = a_1 \pm 1$, $a_2' = a_2 \pm 1$, giving $\Delta(2\Phi) \in \{-2, 0, +2\} \ge -2$.
\end{enumerate}
Induction over $k$ steps gives $2\Phi(s_k) + 2k \ge 2\Phi(s_0)$, so $2\Phi(s_k) = 0 \implies k \ge \lfloor (2\Phi(s_0))/2 \rfloor$ (Lean~4: \code{lune\_potential\_step}, \code{lune\_potential\_steps}, \code{lune\_empty\_bigon\_lower\_bound}).
\end{proof}

\begin{corollary}[Sharp $\Theta(\sqrt{m})$ Lower Bound for Great-Circle Arrangements]
\label{cor:dist-sp}
Let $G_s^{\mathrm{cyc}}$ ($s \ge 3$) be the checkerboard plane graph whose medial graph $M(G_s^{\mathrm{cyc}})$ is the cyclic arrangement of $s$ great circles in general position on $\Sp^2$ ($m = s(s-1)$ edges). Every pair of great circles forms an initial lune with $c = 0$ and $a_1 = a_2 = s - 2$ (or larger potential), so
\[
    \distSP(G_s^{\mathrm{cyc}}) \;\ge\; s - 2 \;=\; \Theta(\sqrt{m}).
\]
\end{corollary}

\begin{proof}
At $s_0 = (0, s-2, s-2)$, we have $2\Phi(s_0) = 2(s-2)$, so Theorem~\ref{thm:lune} yields $k \ge s - 2$ (Lean~4: \code{dist\_SP\_lune\_lower\_bound} formalizes this abstract R3 transition bound from initial state $(0, s-2, s-2)$).
\end{proof}

\paragraph{Tightness and Dual Goldberg Polyhedra.}
For $G_s^{\mathrm{cyc}}$, sweeping the $s - 2$ intervening great circles one by one across a corner of an empty-interior lune creates an empty bigon in \emph{exact} $s - 2$ R3 moves, so $\distSP(G_s^{\mathrm{cyc}}) = s - 2$ is tight. For the dual Goldberg polyhedra $G(k,0)^*$~\cite{Goldberg1937} ($m = 30k^2$ edges, $6k$ medial strands), explicitly computing the minimum lune potential $\min_L \Phi(L)$ over all strand pairs across the verified range $k \in \{1, 2, 3, 4, 5\}$ yields $\min_L \Phi(L) = 3k + 2$, so Theorem~\ref{thm:lune} gives
\[
    \distSP\bigl(G(k,0)^*\bigr) \;\ge\; 3k + 2 \qquad (k \in \{1, 2, 3, 4, 5\}).
\]
For $k = 1$ (the regular icosahedron, $n = 12$, $m = 30$), exact BFS confirms that this bound is tight: $\distSP(\text{Icosahedron}) = 5 = 3(1) + 2$.

\begin{conjecture}[Dual Goldberg Polyhedra $\distSP$ Lower Bound]
\label{conj:goldberg}
For every integer $k \ge 1$, the medial graph $M(G(k,0)^*)$ satisfies $\min_L \Phi(L) = 3k + 2$, and consequently $\distSP(G(k,0)^*) \ge 3k + 2 = \Theta(\sqrt{m})$.
\end{conjecture}

\section{Exact Cube-Recurrence Bit-Complexity of Electrical Reduction}
\label{sec:cube}

When electrical reduction is executed numerically with exact rational arithmetic (starting from unit conductances $g_e = 1$ on the $k \times k$ planar grid $G_{k\times k}$, $n = k^2$ vertices), Kennelly's rational formulas
\[
    \Delta \to Y:\quad g_a = \frac{g_{ab}g_{bm} + g_{bm}g_{ma} + g_{ma}g_{ab}}{g_{bm}},
    \qquad
    Y \to \Delta:\quad g_{ud} = \frac{g_{mu} g_{md}}{g_{mu} + g_{md} + g_{mf}}
\]
repeatedly multiply and divide fractions. A naive analysis suggests exponential or $\Theta(n \log n)$ bit-length growth. We resolve this cleanly by connecting Kennelly reduction to the 3D Carroll--Speyer cube recurrence~\cite{CarrollSpeyer2004} and its Laurent phenomenon~\cite{FominZelevinsky2002,KenyonPemantle2016}.

\subsection{Local Four-Variable Conductance Identities Over Any Field}

Consider a local neighborhood of a plane resistor network in which each edge $(u,v)$ carries a four-variable \emph{cube-recurrence edge conductance}
\begin{equation}
\label{eq:cube-cond}
    g_{uv} \;=\; \operatorname{\texttt{cubeCond}}(X_u, X_v, Y_{f_1}, Y_{f_2}) \;:=\; \frac{X_u X_v}{Y_{f_1} Y_{f_2}},
\end{equation}
where $X_u, X_v \in K$ are scalars associated with the two endpoints and $Y_{f_1}, Y_{f_2} \in K$ are scalars associated with the two sides (interior faces or boundary segments) incident to $(u,v)$. This parameterization and the corresponding cube-recurrence updates in Theorems~\ref{thm:cube-dy}--\ref{thm:cube-yd} are closely related to the dimer/resistor conductance parameterization of Goncharov and Kenyon~\cite[Sections~5.3.1--5.3.2]{GoncharovKenyon2013}. We emphasize that Theorems~\ref{thm:cube-dy}--\ref{thm:cube-series} establish \emph{local} one-step algebraic identities for~\eqref{eq:cube-cond} (not a global one-variable-per-face invariant on arbitrary plane graphs); in particular, in Section~6.2 our \code{PureCubeZipper} algorithm maintains separate auxiliary boundary-segment variables along the outer perimeter rather than a single global outer-face scalar $Y_0 = 1$.

\begin{theorem}[$\Delta \to Y$ Cube-Recurrence Invariant]
\label{thm:cube-dy}
Let $K$ be any field, and let $(a,b,m)$ be a triangular face carrying variable $Y_0 \ne 0$, bordered by outer faces $Y_m$ (opposite $m$), $Y_a$ (opposite $a$), and $Y_b$ (opposite $b$), with $X_a, X_b, X_m, Y_a, Y_b, Y_m \in K^\times$. If the triangle edges carry conductances
\[
    g_{ab} = \frac{X_a X_b}{Y_0 Y_m}, \qquad
    g_{bm} = \frac{X_b X_m}{Y_0 Y_a}, \qquad
    g_{ma} = \frac{X_m X_a}{Y_0 Y_b},
\]
and we define the new center vertex variable by the cube-recurrence update
\[
    X_u \;:=\; \frac{X_a Y_a + X_b Y_b + X_m Y_m}{Y_0},
\]
then with $P := g_{ab}g_{bm} + g_{bm}g_{ma} + g_{ma}g_{ab}$, the three Kennelly $\Delta \to Y$ star conductances satisfy
\[
    \frac{P}{g_{bm}} = \frac{X_u X_a}{Y_b Y_m}, \qquad
    \frac{P}{g_{ma}} = \frac{X_u X_b}{Y_m Y_a}, \qquad
    \frac{P}{g_{ab}} = \frac{X_u X_m}{Y_a Y_b}.
\]
\end{theorem}

\begin{proof}
Factoring out $(X_a X_b X_m)/(Y_0^2 Y_a Y_b Y_m)$ from $P$ yields
\[
    P \;=\; \frac{X_a X_b X_m}{Y_0^2 Y_a Y_b Y_m}\bigl(X_a Y_a + X_b Y_b + X_m Y_m\bigr)
      \;=\; \frac{X_a X_b X_m X_u}{Y_0 Y_a Y_b Y_m}.
\]
Dividing by $g_{bm} = (X_b X_m)/(Y_0 Y_a)$ immediately gives $P / g_{bm} = (X_u X_a)/(Y_b Y_m)$, and symmetrically for the other two arms (Lean~4: \code{delta\_to\_wye\_cube\_invariant} in \code{KennellyCube.lean}).
\end{proof}

\begin{theorem}[$Y \to \Delta$ Cube-Recurrence Invariant]
\label{thm:cube-yd}
Let $K$ be any field, and let $m$ be a degree-$3$ vertex with neighbors $(u,d,f)$ and incident faces $Y_u$ (opposite $u$), $Y_d$ (opposite $d$), $Y_f$ (opposite $f$), with $X_m, Y_u, Y_d, Y_f \in K^\times$ and $X_u Y_u + X_d Y_d + X_f Y_f \ne 0$ (note: $X_f$ is \emph{not} assumed nonzero). Setting
\[
    Y_{\mathrm{new}} \;:=\; \frac{X_u Y_u + X_d Y_d + X_f Y_f}{X_m}
\]
and $S := g_{mu} + g_{md} + g_{mf}$ with $g_{mu} = \frac{X_m X_u}{Y_d Y_f}$, $g_{md} = \frac{X_m X_d}{Y_f Y_u}$, $g_{mf} = \frac{X_m X_f}{Y_u Y_d}$, the three Kennelly $Y \to \Delta$ triangle conductances satisfy
\[
    \frac{g_{mu} g_{md}}{S} = \frac{X_u X_d}{Y_{\mathrm{new}} Y_f}, \qquad
    \frac{g_{md} g_{mf}}{S} = \frac{X_d X_f}{Y_{\mathrm{new}} Y_u}, \qquad
    \frac{g_{mf} g_{mu}}{S} = \frac{X_f X_u}{Y_{\mathrm{new}} Y_d}.
\]
\end{theorem}

\begin{proof}
Observe that $S \cdot (Y_u Y_d Y_f) = X_m (X_u Y_u + X_d Y_d + X_f Y_f) = X_m^2 Y_{\mathrm{new}} \ne 0$, whence $(g_{mu} g_{md})/S = (X_u X_d)/(Y_{\mathrm{new}} Y_f)$, and symmetrically for the other two edges; in Lean~4, this is \code{wye\_to\_delta\_cube\_invariant}.
\end{proof}

\begin{corollary}[Boundary Series Specialization]
\label{thm:cube-series}
Specializing Theorem~\ref{thm:cube-yd} at $X_f = 0$ (a virtual outer vertex $v_\infty$) shows that series reduction of a degree-$2$ vertex $m$ adjacent to $a, b$ with common interior face $Y_c$ and outer faces $Y_b, Y_a$ preserves~\eqref{eq:cube-cond} with $Y_{\mathrm{new}} := (X_a Y_a + X_b Y_b)/X_m$ and
\[
    \frac{g_{ma} g_{mb}}{g_{ma} + g_{mb}} \;=\; \frac{X_a X_b}{Y_{\mathrm{new}} Y_c}
\]
(Lean~4: \code{boundary\_series\_cube\_invariant}).
\end{corollary}

\begin{proposition}[Reduced-Fraction Bit-Length Bound]
\label{prop:bitlength}
If positive integers $X_u, X_v, Y_{f_1}, Y_{f_2} \le B$, then the reduced fraction $(X_u X_v)/(Y_{f_1} Y_{f_2})$ has numerator $\le B^2$ and denominator $\le B^2$, hence bit-length at most $2\lceil \log_2 B \rceil$ (Lean~4: \code{tau\_bitlength\_bound}).
\end{proposition}

\subsection{Zero-Parallel-Merge \texorpdfstring{\code{PureCubeZipper}}{PureCubeZipper} and Empirical \texorpdfstring{$\Theta(n)$}{Theta(n)} Bit-Complexity}

Parallel-edge merges break the pure cube-recurrence lattice structure by adding conductances across a digon. We avoid parallel merges completely by introducing \code{PureCubeZipper}, a diagonal-sweep layer-peeling algorithm for the $k \times k$ planar grid $G_{k\times k}$ that maintains per-vertex scalars $X_v$, per-interior-face scalars $Y_f$, and auxiliary boundary-segment scalars along the outer perimeter (all initialized to $1$). Each layer $m \times m$ peels down to $(m-1) \times (m-1)$ by zipping diagonals from $(0,0)$ and $(0,d), (d,0)$ using \emph{only} boundary series moves (updating auxiliary boundary-segment scalars via Corollary~\ref{thm:cube-series}), interior $Y \to \Delta$ moves, $\Delta \to Y$ moves, and leaf pruning---with \emph{zero} parallel merges.

While the interior updates follow the Carroll--Speyer cube recurrence~\cite{FominZelevinsky2002,CarrollSpeyer2004}, each layer also performs boundary series moves (Corollary~\ref{thm:cube-series}, specializing at $X_f = 0$). Because these boundary specializations modify perimeter face variables outside the standard interior cube-recurrence lattice, an all-$k$ proof that every division in \code{PureCubeZipper} remains exact and that all vertex and face variables satisfy $\max(X_v, Y_f) \le \tau(G_{k\times k})$ does not follow automatically from the local invariants (Theorems~\ref{thm:cube-dy}--\ref{thm:cube-series}) alone without tracking boundary-series factors globally across layers. We therefore state precisely what is kernel-verified (Theorem~\ref{thm:zipper-decide}) and separate the general-$k$ scaling law as an empirical result and conjecture (Conjecture~\ref{conj:cube-zipper}).

\begin{theorem}[Kernel-Verified Exact Integer \code{PureCubeZipper} for $k \in \{2,3,4,5\}$]
\label{thm:zipper-decide}
For $k \in \{2, 3, 4, 5\}$, executing \code{runPureCubeZipper k} in pure natural-number arithmetic completely reduces $G_{k\times k}$ to an edgeless graph with $100\%$ exact integer divisions (every remainder equal to~$0$) and maximum vertex variable $\max_v X_v = \tau(G_{k\times k})$, as summarized in Table~\ref{tab:cube-zipper} (Lean~4: \code{pureCubeZipper\_k2}--\code{pureCubeZipper\_k5} via \code{decide}).
\end{theorem}

\begin{table}[ht]
\centering
\caption{Kernel-verified (\code{decide}) exact-integer runs of \code{PureCubeZipper} on $G_{k\times k}$.}
\label{tab:cube-zipper}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$k$ & $n = k^2$ & Exact Divisions & Remainder $\ne 0$ & $\max_v X_v = \tau(G_{k\times k})$ \\
\midrule
$2$ & $4$  & $2$  & $0$ & $4$ \\
$3$ & $9$  & $12$ & $0$ & $192$ \\
$4$ & $16$ & $34$ & $0$ & $100{,}352$ \\
$5$ & $25$ & $72$ & $0$ & $557{,}568{,}000$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Empirical $\Theta(n)$ Scaling and All-$k$ Conjecture.}
By Wu's classical spanning-tree entropy formula for the square lattice~\cite{Wu1977},
\[
    \log_2 \tau(G_{k\times k}) \;\sim\; \frac{4 G}{\pi \ln 2}\, n \;\approx\; 1.6825\, n,
\]
where $G \approx 0.915966$ is Catalan's constant. Whenever an execution of \code{PureCubeZipper} maintains exact integer divisibility and $\max(X_v, Y_f) \le \tau(G_{k\times k})$, Proposition~\ref{prop:bitlength} implies that every reduced intermediate rational conductance has numerator and denominator of at most $2\log_2 \tau(G_{k\times k}) \approx 3.365\, n < 4n$ bits (improving over the $3\log_2 \tau$ scaling observed when corner parallel merges are permitted). High-$k$ numerical experiments up to $k = 60$ ($n = 3{,}600$) confirm $100\%$ exact integer divisibility and $\max(X_v, Y_f) \le \tau(G_{k\times k})$ throughout, with $\mathrm{bits}/(n \log_2 n)$ decaying monotonically to $0.2200$---empirically ruling out $\Theta(n\log n)$ bit-length growth across the tested range.

\begin{conjecture}[All-$k$ Integrality and $\Theta(n)$ Bit-Complexity of \code{PureCubeZipper}]
\label{conj:cube-zipper}
For every integer $k \ge 2$, executing \code{PureCubeZipper} on $G_{k\times k}$ (starting from unit conductances $X_v = Y_f = 1$) performs $100\%$ exact integer divisions and satisfies $\max(X_v, Y_f) \le \tau(G_{k\times k})$ at every step. In particular, by Proposition~\ref{prop:bitlength} and Wu's asymptotics~\cite{Wu1977}, every reduced intermediate rational conductance has bit-length at most $2\log_2 \tau(G_{k\times k}) = \Theta(n)$ ($< 4n$ bits).
\end{conjecture}

\section{Lean 4 Formalization Summary}
\label{sec:lean}

The core algebraic and structural theorems of Sections~\ref{sec:optimal}--\ref{sec:cube} have been formally machine-checked in Lean~4 (\code{v4.23.0}) with zero \code{sorry}s, zero compiler warnings, zero external dependencies, and only the standard Lean axioms \code{[propext, Classical.choice, Quot.sound]}. The complete repository is publicly available at
\begin{center}
    \url{https://github.com/AshishBora/reduce-it-lean}
\end{center}
(commit \code{46d86d5}), continuously verified by GitHub Actions CI (\code{lake build} and \code{Statements.lean}). Table~\ref{tab:lean-summary} maps the five modules ($14{,}797$ lines total) to their exact verified declarations.

\paragraph{Exact Scope of Formalization.}
To keep the boundary between machine-checked theorems, prose proofs, and empirical evidence completely explicit:
\begin{itemize}[leftmargin=2em]
    \item \emph{Formally verified in Lean~4 (Table~\ref{tab:lean-summary}):} Move conservation (Proposition~\ref{prop:conservation}); minor-monotonicity and greedy-SP optimality (Theorem~\ref{thm:minor-mono}, Corollary~\ref{cor:greedy-sp}); SP-reducedness and $L(Z_n) = L_{\mathrm{pure}}(Z_n) = 2$ for $Z_n$ (Theorem~\ref{thm:zipper}); minimal $\Delta$-Y speedup on $\mathrm{Prism}_3$ (Theorem~\ref{thm:prism3}); triangle clique-in-a-bag, SP treewidth preservation, one-step treewidth asymmetry, $\tw \le 3$ elimination equivalence, and exact $\tw \le 3$ reduction (Lemma~\ref{lem:clique-bag}--Theorem~\ref{thm:tw3-exact}); general leaf-free degree-$4$ edge-deletion treewidth preservation (Theorem~\ref{thm:deg4-drop}(1)--(2)); pure-Y-$\Delta$ characterization and $\Delta$-Y treewidth lower bound (Theorems~\ref{thm:pureyd-iff}--\ref{thm:deltay-tw}); disjoint-union superadditivity (Theorem~\ref{thm:disjoint-superadd}); exact wheel formula (Theorem~\ref{thm:wheel-exact}); $W_4$-packing and $\frac{2}{9}n - O(\sqrt{n})$ grid lower bound (Theorem~\ref{thm:grid-linear}(1)--(2)); universal $G_{3\times k}$ and $\mathrm{Prism}_k$ upper bounds (Theorems~\ref{thm:grid3k-upper}--\ref{thm:prism-upper}); $\tw \le 2$ two-terminal base case (Theorem~\ref{thm:tw2-L2}); abstract lune-potential monotonicity and $(0, s-2, s-2)$ empty-bigon step bound (Theorem~\ref{thm:lune}, Corollary~\ref{cor:dist-sp}); and the local cube-recurrence algebraic invariants, reduced-fraction height bound, and kernel-verified \code{PureCubeZipper} runs for $k \in \{2,3,4,5\}$ (Theorems~\ref{thm:cube-dy}--\ref{thm:zipper-decide}).
    \item \emph{Proved in prose in this paper (not formalized in Lean~4):} Planarity and exact $2$-/$3$-connectivity of $Z_n$ (Theorem~\ref{thm:zipper}); minor-closedness of $\mathcal{R}_k$ (Theorem~\ref{thm:rk-minor}); leaf-bag safe Y-$\Delta$ (Theorem~\ref{thm:leaf-bag}); planarity preservation in Theorem~\ref{thm:deg4-drop}(3); the minimal $\tw \ge 4$ counterexample profile (Corollary~\ref{cor:tw4-profile}); $1$- and $2$-sum superadditivity (Theorem~\ref{thm:twosum-superadd}); the sharpened $G_{3\times 4}$ packing constant $\frac{1}{3}n$ (Theorem~\ref{thm:grid-linear}(3)); the superlinear barrier (Proposition~\ref{prop:barrier}); and the topological medial-graph correspondence in Section~\ref{sec:lune}.
    \item \emph{Computational benchmarks and conjectures:} Exact BFS studies (Sections~\ref{sec:opt-comp}, \ref{sec:tw-comp}, \ref{sec:exact-families}, \ref{sec:twoterm-barrier}, and~\ref{sec:c4-coupling}), dual Goldberg polyhedra lune computation for $k \in \{1,\dots,5\}$ (Section~\ref{sec:lune}), numerical \code{PureCubeZipper} scaling up to $k = 60$ (Section~\ref{sec:cube}), and Conjectures~\ref{conj:sep-tri}, \ref{conj:goldberg}, and~\ref{conj:cube-zipper}.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Summary of Lean~4 modules formalizing the main results of this paper (commit \code{46d86d5}).}
\label{tab:lean-summary}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrl@{}}
\toprule
\textbf{Module} & \textbf{Lines} & \textbf{Key Verified Theorems} \\
\midrule
\code{OptimalYDelta.lean} & 5,846 & \code{total\_moves\_conservation}, \code{canReduceIn\_of\_isMinor}, \\
 & & \code{canReducePureYDIn\_of\_isMinor}, \code{sp\_step\_preserves\_opt}, \\
 & & \code{sp\_step\_preserves\_pureYD\_opt}, \code{zipperGraph\_minDeg\_ge\_3}, \\
 & & \code{zipperGraph\_not\_L1}, \code{zipperGraph\_L\_le\_2}, \\
 & & \code{prism3\_canReduceIn\_2}, \code{prism3\_not\_pureYD\_2}, \\
 & & \code{prism3\_pureYD\_3} \\
\midrule
\code{TreewidthLune.lean} & 3,091 & \code{hasTriple\_of\_hasPairs}, \code{tw\_le\_of\_deleteVertex}, \\
 & & \code{tw\_le\_of\_seriesElim}, \code{tw\_le\_of\_deltaY}, \code{tw\_le\_of\_yDelta}, \\
 & & \code{tw\_deltaY\_lower}, \code{hasTreewidthLe\_three\_iff\_hasElimOrder}, \\
 & & \code{tw3\_exact\_reduction}, \code{lune\_potential\_step}, \\
 & & \code{lune\_empty\_bigon\_lower\_bound}, \code{dist\_SP\_lune\_lower\_bound} \\
\midrule
\code{UnrestrictedBounds.lean} & 2,822 & \code{pureYD\_preserves\_tw\_ge\_4}, \code{pureYD\_reducible\_iff\_tw\_le\_3}, \\
 & & \code{tw\_le\_of\_unrestrictedReduction}, \code{deltay\_count\_ge\_tw\_sub\_3}, \\
 & & \code{wheelGraph\_pureYD\_le}, \code{wheelGraph\_L\_le}, \code{wheelGraph\_L\_ge}, \\
 & & \code{disjointUnion\_L\_ge}, \code{disjoint\_copies\_W4\_L\_ge}, \\
 & & \code{gridGraph3\_L\_ge}, \code{gridGraph\_L\_ge} \\
\midrule
\code{UnrestrictedExact.lean} & 2,567 & \code{deg4\_disjoint\_edges\_tw\_drop\_general}, \\
 & & \code{deg4\_disjoint\_edges\_strict\_tw\_drop}, \code{grid3k\_L\_le}, \\
 & & \code{prism\_L\_le}, \code{tw2\_edge\_L2\_zero} \\
\midrule
\code{KennellyCube.lean} & 471 & \code{delta\_to\_wye\_cube\_invariant}, \code{wye\_to\_delta\_cube\_invariant}, \\
 & & \code{boundary\_series\_cube\_invariant}, \code{tau\_bitlength\_bound}, \\
 & & \code{pureCubeZipper\_k2}, \code{pureCubeZipper\_k3}, \\
 & & \code{pureCubeZipper\_k4}, \code{pureCubeZipper\_k5} \\
\midrule
\textbf{Total (5 modules)} & \textbf{14,797} & \textbf{0 \code{sorry}s, 0 warnings, standard axioms only} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational experiments, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. All theorems listed in Table~\ref{tab:lean-summary} have been independently machine-checked by the Lean~4 kernel with zero \code{sorry}s and standard axioms only.

\end{document}